\documentclass[11pt]{amsart}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage[margin=1.15in]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{tikz}
\usepackage[hidelinks]{hyperref}
\hypersetup{%
  pdftitle={Random Even Subgraphs and the Four-Thirds Conjecture for 2/3-Uniform Points},
  pdfauthor={James Kurz}}

\theoremstyle{plain}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{conjecture}[theorem]{Conjecture}
\theoremstyle{definition}

\theoremstyle{remark}

\numberwithin{equation}{section}

\newcommand{\E}{\mathbb{E}}            
\newcommand{\R}{\mathbb{R}}
\newcommand{\F}{\mathbb{F}}
\newcommand{\cyc}{\mathcal{C}}         
\newcommand{\join}{\mathcal{J}}        
\newcommand{\one}{\mathbf{1}}
\newcommand{\odd}{\operatorname{odd}}
\newcommand{\sep}{\mathrm{SEP}}        
\newcommand{\prism}{\mathbin{\square}} 

\begin{document}

\title[Random even subgraphs and $2/3$-uniform points]{Random Even
Subgraphs and the Four-Thirds Conjecture for $2/3$-Uniform Points}

\author{James Kurz}
\address{Independent Researcher}
\email{james.kurz@gmail.com}
\thanks{ORCID: 0009-0005-1784-7675}


\begin{abstract}
We prove that in every $3$-edge-connected cubic graph the vector with all
entries $8/9$ dominates a convex combination of tours. This settles a
conjecture that goes back to Seb\H{o}, Benchetrit and Stehl\'{\i}k, in the
formulation of Haddadan, Newman and Ravi. Equivalently, the four-thirds conjecture holds at
every $2/3$-uniform point of the subtour polytope. The proof starts from a
two-line experiment. Draw a uniformly random element of the binary cycle
space of the support, then join its components by a doubled minimum spanning
tree. For nonnegative costs the expected cost is at most $11/8-3/(4n)$ times
the cost of a $2/3$-uniform point of order $n$, and at most $11/8-5/(8n)$
times the cost of a half-integral point of order $n\ge5$ with only degree cuts
tight (a degree-cut point). For half-integral $s$-$t$ paths of order $n\ge6$, starting with a
uniform $\{s,t\}$-join gives the factor $11/8-5/(8(n-1))$ when identifying the
endpoints produces such a support. The limit $11/8$ is asymptotically sharp for uniform even
sampling followed by doubled completion. We reach $4/3$ on cubic graphs by
changing the law on short circuits. We conjecture that every even-order
half-integral degree-cut support has a perfect matching with
$3$-edge-connected complement. We show that this would give $4/3$ at every
half-integral degree-cut point, of even or odd order, that minimizes a metric
cost over the subtour polytope. The theorem on cubic graphs has a complete formal
proof in Lean~4.
\end{abstract}

\maketitle

\section{Introduction}\label{sec:intro}

\subsection{The question}

A \emph{tour} of a graph $G=(V,E)$ is a connected spanning multiset of its
edges in which every vertex has even degree. Write $W_e$ for the number of
copies of $e$ in a tour $W$. An Euler circuit of $W$ visits every vertex, so
for a metric cost $c$ it can be shortcut to a Hamiltonian cycle of cost at
most $c\cdot W$. The \emph{subtour polytope} $\sep(n)$ consists of the vectors
$x\ge0$ on the edges of the complete graph on a set $V$ of $n\ge 3$ vertices
that satisfy
\[
 x(\delta(v))=2\quad(v\in V),\qquad
 x(\delta(S))\ge 2\quad(\varnothing\ne S\subsetneq V).
\]
Here $\delta(S)$ is the set of edges with exactly one end in $S$. The
constraint for a pair $\{u,v\}$ gives $x_{uv}\le1$ when $n\ge3$.
The four-thirds conjecture asserts that a shortest Hamiltonian cycle costs at
most $4/3$ times the minimum of $c\cdot x$ over $\sep(n)$, for every metric
$c$. Goemans~\cite{Goemans1995} and Carr and Vempala~\cite{CarrVempala2004}
gave an equivalent form without costs: for each $x\in\sep(n)$ the vector
$\tfrac43x$ dominates a convex combination of tours in the support of $x$.
Wolsey~\cite{Wolsey1980} proved this with $3/2$ in place of $4/3$. Karlin,
Klein and Oveis Gharan~\cite{KKOgap} improved the constant to $3/2-\varepsilon$
for a small $\varepsilon>0$.

A point $x\in\sep(n)$ is \emph{$2/3$-uniform} if every coordinate is a multiple
of $2/3$. Since $x_e\le1$, the coordinates are $0$ and $2/3$, the degree
constraints make the support cubic, and the cut constraints say that it is
$3$-edge-connected. Thus the $2/3$-uniform points are the vectors
$\tfrac23\one_E$ with $(V,E)$ a simple $3$-edge-connected cubic graph.
Following Boyd and Seb\H{o}~\cite{BoydSebo} and Haddadan, Newman and
Ravi~\cite{HNR}, we say that $G$ has an \emph{$\alpha$-uniform tour cover} if
the vector $\alpha\one_E$ dominates a convex combination of tours of $G$. In
other words, some random tour satisfies $\E W_e\le\alpha$ for all edges at
once. Every $3$-edge-connected cubic graph has a $1$-uniform tour cover. In
joint work with Benchetrit and Stehl\'{\i}k, Seb\H{o}~\cite{SBS} asked whether
the bound $1$ can be improved and pointed out the value
$\tfrac89=\tfrac43\cdot\tfrac23$ predicted by the four-thirds conjecture; see
also~\cite{BoydSebo}. Haddadan, Newman and Ravi state the cubic $8/9$ assertion
explicitly as \cite[Conjecture~2]{HNR}. Haddadan
and Newman~\cite[Conjecture~4]{HN} give it the form
$\tfrac43x\in\mathrm{TSP}(K_n)$ for every $2/3$-uniform point $x$, where
$\mathrm{TSP}(K_n)$ is the convex hull of the tours of $K_n$. We prove it.

\begin{theorem}\label{thm:main}
Let $G$ be a simple $3$-edge-connected cubic graph. There is a random tour $W$
of $G$ with $W_e\in\{0,1,2\}$ and
\[
 \E W_e\le \tfrac89\qquad\text{for every }e\in E(G).
\]
\end{theorem}

The Haddadan--Newman formulation asks for $\E W_e=\tfrac89$ rather than
$\E W_e\le\tfrac89$, and equality can be reached without raising any
multiplicity above two, by adding copies only of unused edges. Let $W$ be as in
Theorem~\ref{thm:main} and put $\mu_e=\E W_e$. Then
\[
 \mu_e+2\Pr(W_e=0)=2-\Pr(W_e=1)\ge1>\tfrac89 ,
\]
so $\Pr(W_e=0)>0$ and
$q_e=(\tfrac89-\mu_e)/\bigl(2\Pr(W_e=0)\bigr)$ lies in $[0,1]$. Given $W$, add
two copies of each edge $e$ with $W_e=0$, independently with probability $q_e$.
Parity and connectivity are unaffected, all multiplicities remain in
$\{0,1,2\}$, and every mean is exactly $\tfrac89$. Nor is anything lost by the
bound of two on the multiplicities. Pairs of copies can be removed from larger
multiplicities, and this leaves the parities and the support unchanged.

It does not matter either whether parallel edges are allowed. A loopless
$3$-edge-connected cubic multigraph with at least four vertices is simple,
because a parallel pair leaves at most two edges around its ends. The
remaining case is two vertices joined by three edges. There a uniformly
chosen pair of the three edges is a tour with all means equal to $2/3$.

Previous bounds of this kind are $18/19$ by Haddadan, Newman and
Ravi~\cite[Theorem~1]{HNR} and $17/18$ by Haddadan and
Newman~\cite[Theorem~1.5]{HN}. In an earlier preprint~\cite{KurzCovers} the author
obtained $14/15$, and $8/9$ for bipartite graphs, under the hypothesis that the
nontrivial four-edge cuts are laminar after splitting along the nontrivial
three-edge cuts. Theorem~\ref{thm:main} removes that hypothesis and the
restriction to bipartite graphs. The construction in~\cite{KurzCovers} is
deterministic and the present one is not.

Roberts~\cite{Rob26} gives a Lean proof of the same value $\frac89$ for
$3$-edge-connected cubic bipartite graphs in which no two four-edge cuts, each
contained in a perfect matching, cross, and on $n\ge6$ vertices obtains tours of
mean cost at most $(\frac43-\frac2n)\,c\cdot x$ there. Theorem~\ref{thm:main}
assumes neither bipartiteness nor the condition on four-edge cuts, but it does
not include this additional saving.

\subsection{The experiment}

The proof grew out of the following experiment, which makes sense in any
connected graph $G$ with nonnegative edge costs $c$. An edge set is
\emph{even} if it has even degree at every vertex.
\begin{enumerate}
\item[(1)] Draw a uniformly random even set $U\subseteq E(G)$.
\item[(2)] Contract the components of $(V,U)$, take a minimum-cost spanning
tree $D$ of the resulting graph, and output $W=\one_U+2\cdot\one_D$.
\end{enumerate}
The empty set is even, and an isolated vertex of $(V,U)$ is a component.
Doubling $D$ preserves parity, so $W$ is a tour. No edge of $U$ joins two
components, so its multiplicities are at most two. The even sets form the
binary cycle space, and step (1) amounts to adding fundamental circuits
according to independent fair coins. The experiment therefore runs in
polynomial time.

On simple $3$-edge-connected cubic graphs of order $n$ the two lines have
expected cost at most
$\bigl(\tfrac{11}8-\tfrac3{4n}\bigr)c\cdot x$ at $x=\tfrac23\one_E$. This is
Theorem~\ref{thm:cubic-uniform}. Its proof contains the bound on the number of
circuits in a uniform even set on which Theorem~\ref{thm:main} rests. The
experiment also applies to half-integral points. We say that $x\in\sep(n)$ is a
\emph{degree-cut point} if $x(\delta(S))=2$ holds only when $|S|=1$ or
$|S|=n-1$.

\begin{theorem}\label{thm:quartic}
Let $n\ge5$ and let $x\in\sep(n)$ be a half-integral degree-cut point. For
every nonnegative cost $c$ the experiment, run on the support of $x$, returns
a tour of expected cost at most
$\bigl(\tfrac{11}8-\tfrac5{8n}\bigr)c\cdot x$. Moreover, there is a random
tour $W=\one_U+2\cdot\one_D$ with $U$ uniform and
\[
 \E W_e\le\Bigl(\frac{11}8-\frac5{8n}\Bigr)x_e
 \qquad\text{for every edge }e.
\]
\end{theorem}

The parity of $n$ plays no role. For even $n$, Haddadan and
Newman~\cite[Theorem~1.7]{HN} proved $31/21$ on this class. Klein and
Taziki~\cite[Theorem~1.2]{KleinTaziki} proved $1.4671$ for even $n$ and
$1.4671+O(1/n)$ for odd $n$. An earlier preprint of the author~\cite{KurzDegree}
gave $187/128$ for both parities. Wu and Peng~\cite{WuPeng2026} obtained
$5841/4000=1.46025$, with a further saving of $8569/(12000n)$ for odd $n$, and
$13/9$ when the support is bipartite. Theorem~\ref{thm:quartic} improves these
numerical guarantees.

A similar argument handles paths, with a different starting law. Fix distinct $s,t\in V$. The path relaxation
consists of the vectors $x\ge0$ with $x(\delta(s))=x(\delta(t))=1$, with
$x(\delta(v))=2$ for the other vertices, and with $x(\delta(S))\ge1$ or
$x(\delta(S))\ge2$ for $\varnothing\ne S\subsetneq V$, according as $S$
separates $s$ from $t$ or not. An \emph{$s$-$t$ tour} is a connected spanning
multiset of edges whose vertices of odd degree are exactly $s$ and $t$. For a
metric cost it can be shortcut to a Hamiltonian $s$-$t$ path. The experiment
above always returns a multiset without odd vertices, so it never produces an
$s$-$t$ tour. In step (1) we therefore draw a uniform \emph{$\{s,t\}$-join},
that is, a uniformly random edge set whose vertices of odd degree are exactly
$s$ and $t$. Step (2) is unchanged.

\begin{theorem}\label{thm:path}
Let $n\ge6$ and let $x$ be a half-integral point of the $s$-$t$ path
relaxation such that
\begin{equation}\label{eq:path-condition}
 x(\delta(X))\ge3\qquad
 \text{for all }X\subseteq V\setminus\{s,t\}\text{ with }2\le|X|\le n-3 .
\end{equation}
There is a random $s$-$t$ tour $W$ in the support of $x$, with multiplicities
at most two, such that
\[
 \E W_e\le\Bigl(\frac{11}8-\frac5{8(n-1)}\Bigr)x_e
 \qquad\text{for every edge }e .
\]
For a given nonnegative cost, an $s$-$t$ tour whose expected cost is at most
the same multiple of $c\cdot x$ can be sampled in polynomial time.
\end{theorem}

The pair $\{s,t\}$ is tight at every point of the path relaxation, since
$x(\delta(\{s,t\}))=2-2x_{st}\ge2$. Condition~\eqref{eq:path-condition}
excludes all other nontrivial tight sets that do not separate $s$ from $t$. It
says that identifying $s$ and $t$ turns $2x$ into a degree-cut support. Without
a condition of this kind the integrality gap of the path relaxation is at
least $3/2$; see~\cite{SeboVanZuylen}.

For uniform even sampling followed by doubled completion the constant $11/8$ is
asymptotically best possible. Let $C_k\prism K_2$ be the prism over a circuit of length $k$, and
let $C_n^2$ be the graph on $\mathbb Z/n$ in which $i$ is adjacent to $i\pm1$
and $i\pm2$.

\begin{proposition}\label{prop:sharp}
Let $W=\one_U+2\cdot\one_D$ be a random tour of $G$ in which $U$ is a uniform
even set and $D$ is any random edge set, possibly depending on $U$.
\begin{enumerate}
\item[(a)] If $G=C_k\prism K_2$ with $k\ge3$, then the average of $\E W_e$
over the edges is at least $\tfrac{11}{12}-\tfrac2{3k}-\tfrac13 2^{-k}$.
\item[(b)] If $G=C_n^2$ with $n\ge7$, then the average of $\E W_e$ over the
edges is at least $\tfrac{11}{16}-\tfrac1n$.
\end{enumerate}
\end{proposition}

The lower bounds, divided by $\tfrac23$ and $\tfrac12$ respectively, tend to
$11/8$. Together with Theorems~\ref{thm:cubic-uniform} and~\ref{thm:quartic} they
show asymptotic sharpness for uniform even sampling followed by doubled
completion. For unit prices the tree in step (2) has the least possible size
given $U$, and the ratios of the experiment converge to $11/8$ on both
families. Other choices of $D$ can do worse. All these graphs are
Hamiltonian, and for Hamiltonian cubic graphs better bounds are known; see
Section~\ref{subsec:scope}.

The proposition restricts the uniform law only. To pass from $11/8$
to $4/3$ in the cubic case we toggle suitable short circuits of a fixed
$2$-factor, mix the resulting set with the $2$-factor itself, and complete the
two sides of a three-edge cut separately. A circuit can pass through several
blocks of the resulting decomposition. Its toggle must be decided once, while
the connecting trees must stay inside their own shores. The estimates leave a
little room. The ratio they give at $\tfrac23\one_E$ is
$\tfrac43-\tfrac1{15360}$, for given prices and also simultaneously on all
edges; see~\eqref{eq:strict-ratio}. The explicit list of tours constructed in
Section~\ref{subsec:list} is certified only at the target $\tfrac89$.

\subsection{Matchings with highly connected complement}

At a half-integral degree-cut point of order $n\ge5$ the graph with edge set
$\{e:x_e=\tfrac12\}$ is simple and $4$-regular, and every cut with at least two vertices on both sides has at
least six edges. We call such a graph a \emph{quartic atom}. If a perfect
matching is deleted from a quartic atom, a cubic graph remains, and
Theorem~\ref{thm:main} applies to it as soon as it is $3$-edge-connected.

\begin{conjecture}\label{conj:matching}
Every quartic atom $H$ of even order has a perfect matching $M$ such that
$H-M$ is $3$-edge-connected.
\end{conjecture}

\begin{proposition}\label{prop:reduction}
Suppose that Conjecture~\ref{conj:matching} holds. Let $x\in\sep(n)$ be a
half-integral degree-cut point, where $n$ may be even or odd, and suppose that
$x$ minimizes $c\cdot x$ over $\sep(n)$ for a metric $c$. Then some Hamiltonian
cycle costs at most $\tfrac43\,c\cdot x$.
\end{proposition}

For $n=3$ the point $x$ is itself a Hamiltonian cycle, so let $n\ge5$; there is
no such point with $n=4$. If $n$ is even, the proof uses the conjecture only for
the support of $x$ itself. If $n$ is odd, the support has no perfect matching. We then apply the
conjecture to an auxiliary atom of order $4n+4$, and use the slack that the
proof of Theorem~\ref{thm:main} leaves in one block. We have checked the
conjecture by computer on all $1{,}409$ quartic atoms of even order at most
$12$, up to isomorphism, and on further atoms of larger order.
Section~\ref{sec:matching} gives the details. It also explains why the
hypothesis on cuts cannot be weakened to $4$-edge-connectivity, and why one
cannot ask for a distribution on such matchings that contains every edge with
probability $\tfrac14$. The latter is due to Wu and
Peng~\cite[Proposition~1.6(iv)]{WuPeng2026}, with the square of the circuit of
length ten as a smallest example of even order. In a companion study of
general half-integral subtour points with nontrivial $4$-edge
cuts~\cite{Kur26HalfInt}, the same matching-complement conjecture (even in the
weaker form asking only for a bridgeless
complement~\cite[Conjecture~6.8]{Kur26HalfInt}) yields an edgewise $10/7$ tour
bound at every half-integral point, with no optimality assumption on the
point~\cite[Theorem~1.7]{Kur26HalfInt}.

\subsection{Scope}\label{subsec:scope}

The ratios above are measured against $c\cdot x$. In the cubic case
Theorem~\ref{thm:main} yields a tour of cost at most
$\tfrac43\cdot\tfrac23\sum_ec_e$. This is a bound on the integrality gap for
metrics that are minimized over $\sep(n)$ at $\tfrac23\one_E$. It is not a
$4/3$-approximation for arbitrary edge costs on a cubic graph, where the
relaxation may have a much cheaper optimum.

Better constants are known in special cases. For unit costs, after earlier work
in~\cite{BSSS,CorreaLarreSoto,DunikLukotka}, Dvo\v{r}\'ak,
Kr\'al' and Mohar~\cite{DKM} find a spanning closed walk of length at most
$\tfrac97n-1$ in every simple $2$-connected cubic graph. If $G$ is
Hamiltonian, Boyd and Seb\H{o}~\cite{BoydSebo} have a $6/7$-uniform tour cover,
and Haddadan and Newman~\cite[Theorem~1.5]{HN} obtain the factor $87/68$, that
is, a $29/34$-uniform one. Both are stronger than Theorem~\ref{thm:main} on
Hamiltonian graphs.

Theorem~\ref{thm:quartic} concerns degree-cut points only and says nothing
about half-integral points with further tight sets. The general half-integral
problem is studied in
\cite{KKOhalf,GuptaEtAl,KleinTaziki,KurzHalf,WuPeng2026}. For half-integral
cycle-cut instances Jin, Klein and Williamson~\cite{JKW2025} prove $4/3$.
Bhattacharjee~\cite{Bhattacharjee} proves $4/3$ for every half-integral point
$x$ for which the edges of $2x$ decompose into closed trails of length at most
four. This covers some degree-cut points and is stronger than
Theorem~\ref{thm:quartic} there. Lu~\cite{Lu} proves $4/3$ for the
shortest-path metrics of connected simple $4$-regular graphs. In that work the
quartic graph defines the metric. Here it is the support of the fractional
point, and the costs are arbitrary.

\subsection{Organization}

Section~\ref{sec:even} collects what we need about random even sets and proves
the partition test for doubled completions.
Section~\ref{sec:cubic} bounds the number of circuits in a uniform even set of
a cubic graph, proves the bound $\tfrac{11}8-\tfrac3{4n}$, treats prisms, and
extends the bound on edge loads to an arbitrary set of prescribed odd vertices.
Theorem~\ref{thm:quartic} is proved in Section~\ref{sec:quartic} and
Theorem~\ref{thm:path} in Section~\ref{sec:path}. Section~\ref{sec:matching}
discusses Conjecture~\ref{conj:matching} and proves
Proposition~\ref{prop:reduction}, using one estimate from
Section~\ref{sec:budget} for odd orders. The remaining sections prove
Theorem~\ref{thm:main} and do not depend on
Sections~\ref{sec:quartic}--\ref{sec:matching}. Section~\ref{sec:gluing} reduces it to an inequality
for partitions in the blocks obtained by splitting along three-edge cuts,
and defines the random even set. Section~\ref{sec:prescribed} constructs the
$2$-factors that this law uses. Section~\ref{sec:deletions} estimates the effect
of deleting and switching short circuits, and Section~\ref{sec:budget}
combines the estimates. Section~\ref{sec:algorithms} turns the proof into a
randomized algorithm for given prices, and Appendix~\ref{app:slack} constructs a
simultaneous distribution. A reader interested mainly in the cubic theorem can
omit Sections~\ref{sec:quartic}--\ref{sec:matching}.

\section{Even sets and joint completion}\label{sec:even}

Graphs are finite. Parallel edges are allowed and carry distinct labels. Loops
are excluded, and any loops created by a contraction are discarded. We write
$d(X)=|\delta(X)|$. A partition $P$ of $V(G)$ is \emph{connected} if each of its
parts induces a connected subgraph. In that case $G/P$ denotes the graph
obtained by contracting the parts, and $\delta P$ denotes its edge set, that is,
the set of edges of $G$ joining different parts. The facts about uniform even
sets in Section~\ref{subsec:parity} are standard; see Grimmett and
Janson~\cite{GrimmettJanson}, who study random even subgraphs in greater
generality. We give the short proofs because the later arguments use the
fibers of the projections as well as their images.

\subsection{Uniform even sets}\label{subsec:parity}

Let $G=(V,E)$ be connected. For $A\subseteq E$ let $\odd(A)$ be the set of
vertices of odd degree in $(V,A)$. For $T\subseteq V$ put
\[
 \join_T(G)=\{A\subseteq E:\odd(A)=T\},\qquad \cyc(G)=\join_\varnothing(G).
\]
With symmetric difference as addition, $\cyc(G)$ is a vector space over
$\F_2$, the binary cycle space. The members of $\join_T(G)$ are the
\emph{$T$-joins} of $G$.

\begin{lemma}[Parity routing]\label{lem:routing}
Let $S$ be a spanning tree of $G$ and let $|T|$ be even. For every
$Z\subseteq E\setminus S$ there is exactly one $T$-join $A$ with
$A\setminus S=Z$. In particular
\[
 |\join_T(G)|=2^{|E|-|V|+1}
\]
for every $T$ of even size.
\end{lemma}

\begin{proof}
We have to find $Y\subseteq S$ with $\odd(Y)=T'$, where $T'$ is the symmetric
difference of $T$ and $\odd(Z)$ and has even size. At a leaf of $S$ the
requirement decides whether the leaf edge belongs to $Y$. Delete the leaf,
correct the requirement at its neighbor, and continue. The last vertex
imposes no further condition because $|T'|$ is even.
\end{proof}

If a graph is not connected, a $T$-join exists precisely when each component
contains an even number of vertices of $T$, and the lemma applies to the
components separately.

\begin{lemma}[Contraction]\label{lem:contraction}
Let $P$ be a connected partition of $V$, let $|T|$ be even, and let $T/P$ be the
set of parts that contain an odd number of vertices of $T$. If $A$ is uniform
on $\join_T(G)$, then $A\cap\delta P$ is uniform on $\join_{T/P}(G/P)$. Given
$A\cap\delta P$, the sets $A\cap E(G[X])$, $X\in P$, are independent, and each
is uniform among the subsets of $E(G[X])$ that give the vertices of $X$ the
required parities.
\end{lemma}

\begin{proof}
Adding degrees over a part shows that $A\cap\delta P$ is a $T/P$-join of $G/P$.
Conversely, fix $B\in\join_{T/P}(G/P)$. The completions of $B$ to a $T$-join
of $G$ are chosen independently in the parts. In $G[X]$ one needs a
$T_X$-join, where $T_X$ is the symmetric difference of $T\cap X$ and the set of
vertices of $X$ incident with an odd number of edges of $B$. The size of $T_X$
is even by the choice of $B$. By Lemma~\ref{lem:routing} there are
$2^{|E(G[X])|-|X|+1}$ such joins, a number that does not depend on $B$. Thus
all fibers of $A\mapsto A\cap\delta P$ have the same size, and both assertions
follow.
\end{proof}

\begin{lemma}\label{lem:local}
Let $G$ be connected.
\begin{enumerate}
\item[(a)] If $e$ is not a bridge, then a uniform $T$-join contains $e$ with
probability $\tfrac12$, for every $T$ of even size.
\item[(b)] Let $X\subsetneq V$ be nonempty with $G[X]$ connected, and let $j$ be
the number of components of $G-X$. If $U$ is uniform on $\cyc(G)$, then
$U\cap\delta(X)$ is uniform among the subsets of $\delta(X)$ with an even
number of edges to each component of $G-X$. In particular,
\[
 \Pr\bigl(U\cap\delta(X)=\varnothing\bigr)=2^{\,j-d(X)} .
\]
\item[(c)] If $G$ is $k$-edge-connected and $v$ is a vertex of degree $d$, then
$v$ is isolated in $(V,U)$ with probability at most
$2^{\lfloor d/k\rfloor-d}$.
\end{enumerate}
\end{lemma}

\begin{proof}
For (a), adding a circuit through $e$ is an involution of $\join_T(G)$ that
changes the status of $e$. For (b), contract $X$ and the components of $G-X$. The
quotient consists of $j$ bundles of parallel edges at one vertex. Its even
sets are those with an even number of edges in each bundle, and
Lemma~\ref{lem:contraction} says that $U\cap\delta(X)$ is uniform among them.
Every bundle is nonempty, so there are $2^{d(X)-j}$ such sets. In (c) each
component of $G-v$ receives at least $k$ edges from $v$, whence
$j\le\lfloor d/k\rfloor$.
\end{proof}

For a graph $G$ let $C(G)$ be the expected number of components of $(V,U)$ that
contain an edge, where $U$ is uniform on $\cyc(G)$. Isolated vertices do not
contribute to $C(G)$. We call these components \emph{nonempty}.

\begin{lemma}\label{lem:monotone}
If $P$ is a connected partition of $V(G)$, then $C(G/P)\le C(G)$.
\end{lemma}

\begin{proof}
By Lemma~\ref{lem:contraction} we may take $U\cap\delta P$ as the uniform even
set of $G/P$. The image in $G/P$ of a component of $(V,U)$ is connected. For
each nonempty component of the projection choose a component of $(V,U)$
containing one of its edges. Distinct nonempty components of the projection
require distinct source components.
\end{proof}

\subsection{Completion at given prices}\label{subsec:kruskal}

For $A\subseteq E$ and a connected partition $P$ let $\kappa(P,A)$ be the number
of components of the graph with vertex set $P$ and edge set $A\cap\delta P$,
isolated vertices included. Write $\kappa(A)$ for the number of components of
$(V,A)$. Define
\[
 \ell_P(A)=|A\cap\delta P|+2\bigl(\kappa(P,A)-1\bigr)
\]
and, for a random edge set $A$, put $L_A(P)=\E\,\ell_P(A)$.

Let $c\ge0$ be a vector of edge prices. Given $A$, contract the components of
$(V,A)$, discard loops, and run Kruskal's algorithm~\cite{Kruskal} on the
resulting connected graph. Let $D=D(A,c)$ be the spanning tree obtained,
regarded as a subset of $E$. Then $A\cup D$ is connected and spanning, $A$ and
$D$ are disjoint, and $W=\one_A+2\cdot\one_D$ has the same odd vertices as $A$.

The contraction comes first even if some prices vanish. Were one to
add a cheapest edge set making $A$ connected, ties at price zero could add an
edge of $A$ itself, which would then have multiplicity three. Because $D$ is a
spanning tree of the contracted graph, all multiplicities of $W$ lie in
$\{0,1,2\}$.

\begin{lemma}\label{lem:kruskal}
For $t\ge0$ let $P_t$ be the partition of $V$ into the components of
$(V,\{e:c_e\le t\})$. Then
\[
 c(D)=\int_0^\infty\bigl(\kappa(P_t,A)-1\bigr)\,dt .
\]
\end{lemma}

\begin{proof}
After all edges of price at most $t$ have been examined, the current
components are those of $(V,A\cup\{e:c_e\le t\})$. Their number is
$\kappa(P_t,A)$. Kruskal's algorithm therefore still has to choose exactly
$\kappa(P_t,A)-1$ edges, so this is the number of edges of $D$ with price
greater than $t$. Integrate over $t$.
\end{proof}

\subsection{The partition test}\label{subsec:test}

\begin{proposition}\label{prop:test}
Let $A$ be a random edge set in a connected graph $G=(V,E)$, and let $w$ be a
number with $\Pr(e\in A)\le w$ for every edge $e$. Suppose that
\begin{equation}\label{eq:test}
 L_A(P)\le w\,|\delta P|
 \qquad\text{for every connected partition $P$ with at least two parts.}
\end{equation}
\begin{enumerate}
\item[(a)] For every $c\ge0$ the set $W=\one_A+2\cdot\one_{D(A,c)}$
satisfies $\E\,c\cdot W\le w\sum_{e}c_e$.
\item[(b)] There is a joint distribution of $A$ and a random set $D$, with the
given marginal distribution of $A$, such that $D$ is always a spanning tree of
the graph obtained by contracting the components of $(V,A)$ and
$W=\one_A+2\cdot\one_D$ satisfies $\E W_e\le w$ for every edge $e$.
\end{enumerate}
Conversely, a joint distribution as in \textup{(b)} exists only if
\eqref{eq:test} holds.
\end{proposition}

\begin{proof}
Put $b_e=\tfrac12\bigl(w-\Pr(e\in A)\bigr)\ge0$. Subtracting
$\E|A\cap\delta P|$ from both sides of \eqref{eq:test} gives
\begin{equation}\label{eq:deficiency}
 \E\bigl(\kappa(P,A)-1\bigr)\le b(\delta P).
\end{equation}
This holds trivially when $P$ has one part. Apply it to the partitions $P_t$
of Lemma~\ref{lem:kruskal}. An edge of $\delta P_t$ has price greater than $t$,
and $b\ge0$, so
\[
 \E\,c(D(A,c))\le\int_0^\infty b(\delta P_t)\,dt
 \le\int_0^\infty\sum_{e:\,c_e>t}b_e\,dt=\sum_eb_ec_e .
\]
Adding the expected price of $A$ to twice this bound proves (a).

For (b), assign to every value of $A$ a probability distribution on the
spanning trees $D$ of the corresponding contracted graph, and let $K$ be the set
of vectors $(\E W_e)_{e\in E}$ obtained in this way. It is a weighted
Minkowski sum of finitely many polytopes, hence compact and convex, and
$K+\R^E_{\ge0}$ is closed and convex. Suppose that $w\one_E$ does not belong to
this sum. Then there is a vector $c$ with
\[
 w\sum_ec_e<c\cdot y\qquad\text{for all }y\in K+\R^E_{\ge0}.
\]
The orthant forces $c\ge0$. This contradicts (a), since the law of
$\one_A+2\cdot\one_{D(A,c)}$ has its mean in $K$. Hence some $y\in K$ satisfies
$y\le w\one_E$.

For the converse, the edges of $D$ that lie in $\delta P$ must connect the
$\kappa(P,A)$ components of $A\cap\delta P$. Therefore
$W(\delta P)\ge\ell_P(A)$, and taking expectations gives \eqref{eq:test}.
\end{proof}

Parts (a) and (b) are different statements. In (a) the prices are given, the
tree depends on them, and the proof is an algorithm once $A$ can be sampled. In
(b) one distribution serves all prices, but separation only shows that it
exists.

The proposition combines known facts. For a fixed set $A$, the inequalities
\eqref{eq:deficiency} describe the dominant of a spanning tree polytope. This
goes back to Edmonds' work on the greedy algorithm~\cite{EdmondsGreedy} and to
Fulkerson's theory of blocking polyhedra~\cite{Fulkerson}. Averaging over $A$
replaces these dominants by a weighted sum, as in Edmonds' theorem on sums of
polymatroids~\cite{EdmondsSubmodular}. The conversion of price bounds into a
convex combination is used in the same way by Carr and
Vempala~\cite{CarrVempala2004}. We have included the proof because the
integral in Lemma~\ref{lem:kruskal} will be needed again in
Section~\ref{sec:gluing}.

If $A$ is even, the sets $W$ in Proposition~\ref{prop:test} are tours. If
$\odd(A)=\{s,t\}$, they are $s$-$t$ tours. A uniform even set is the
symmetric difference of a random selection of the fundamental circuits of a
spanning tree, each selected with probability $\tfrac12$ independently of the
others. Adding a fixed $T$-join yields a uniform $T$-join. Consequently the
procedure in (a) runs in polynomial time for these laws and rational prices.

\section{Cubic graphs and the uniform law}\label{sec:cubic}

In a cubic graph the nonempty components of an even set are circuits. We bound
their expected number and derive the ratio $11/8$ for the experiment of the
introduction.

\begin{theorem}\label{thm:cubic-uniform}
Let $G$ be a simple $3$-edge-connected cubic graph with $n$ vertices and let $U$
be a uniform even set. For every $c\ge0$,
\[
 \E\,c\cdot\bigl(\one_U+2\cdot\one_{D(U,c)}\bigr)
 \le\Bigl(\frac{11}{12}-\frac1{2n}\Bigr)\sum_{e\in E}c_e .
\]
There is also a random tour $W=\one_U+2\cdot\one_D$ with
$\E W_e\le\frac{11}{12}-\frac1{2n}$ for all edges $e$. Relative to
$x=\tfrac23\one_E$ both bounds have ratio $\frac{11}8-\frac3{4n}$.
\end{theorem}

The main step is the following count. Recall that $C(H)$ is the expected number
of nonempty components of a uniform even set of $H$.

\begin{lemma}\label{lem:circuit-count}
Every loopless $3$-edge-connected cubic multigraph $H$ of order $N\ge2$
satisfies
\begin{equation}\label{eq:circuit-count}
 C(H)\le\frac34+\frac{N-2}{16}.
\end{equation}
\end{lemma}

We first show how the theorem follows, and then prove the lemma.

\subsection{From circuits to partitions}

\begin{lemma}\label{lem:expansion}
Let $J$ be a loopless $3$-edge-connected multigraph with $p\ge2$ vertices and $m$
edges. There is a loopless $3$-edge-connected cubic multigraph $H$ of order
$2(m-p)$ and a connected partition $P$ of $V(H)$ with $H/P=J$.
\end{lemma}

\begin{proof}
Let $v$ be a vertex of degree $d\ge4$ and put $R=J-v$. Choose two edges $a,b$ at
$v$, detach them from $v$, attach them to a new vertex $v'$, and join $v$ to
$v'$ by a new edge. We show that $a$ and $b$ can be chosen so that the new graph
is $3$-edge-connected.

A cut that keeps $v$ and $v'$ on one side is a cut of $J$. Consider a cut that
separates them, and let $Y$ be the set of vertices of $R$ on the side of $v'$. The
cut contains the edge $vv'$, the edges among $a,b$ whose end in $R$ is outside
$Y$, the other edges at $v$ whose end in $R$ is in $Y$, and the edges of $R$
leaving $Y$. We need at least two edges of the last three kinds. If
$Y=\varnothing$ we find $a$ and $b$. If $Y=V(R)$ we find the $d-2\ge2$ other
edges at $v$. So let $Y$ be a nonempty proper subset of $V(R)$.

Suppose first that $R$ is disconnected. Choose $a$ and $b$ with ends in
different components $K_1,K_2$ of $R$. Each $K_i$ receives at least three edges
from $v$. If $Y$ splits $K_i$, an edge of $K_i$ lies in the cut. If
$K_i\subseteq Y$, at least two unchosen edges between $v$ and $K_i$ do. If
$K_i\cap Y=\varnothing$, the chosen edge to $K_i$ does. So $K_1$ and $K_2$
contribute at least one edge each.

If $R$ is connected and bridgeless, any choice of $a$ and $b$ works, since at
least two edges of $R$ leave $Y$. Finally, let $R$ be connected with a
bridge. The tree obtained by contracting the maximal bridgeless connected
subgraphs of $R$ has at least two leaves. Let $L_1,L_2$ be the vertex sets of
the corresponding subgraphs. One edge of $R$ leaves $L_i$, so at least two edges
join $L_i$ to $v$. Let $a$ and $b$ have ends in $L_1$ and $L_2$. We are done
if two edges of $R$ leave $Y$. If only one does, it is a bridge of $R$, and neither $L_1$ nor $L_2$
is split. As before, each $L_i$ then contributes an edge at $v$ or $v'$.

The operation reduces the degree of $v$ by one, creates a vertex of degree
three, and does not change the difference between the numbers of edges and
vertices. Repeating it, we reach a cubic graph $H$. If $H$ has order $N$, then
$\tfrac32N-N=m-p$. Contracting the new edges recovers $J$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:cubic-uniform} from
Lemma~\ref{lem:circuit-count}]
Let $P$ be a connected partition of $V(G)$ with $p\ge2$ parts, and let $m$ be the
number of edges of $J=G/P$. Cuts of $J$ are cuts of $G$, so $J$ is
$3$-edge-connected, and by Lemma~\ref{lem:contraction} the projection of $U$ is
uniform on $\cyc(J)$. By Lemmas~\ref{lem:expansion}, \ref{lem:monotone}
and~\ref{lem:circuit-count},
\[
 C(J)\le\frac34+\frac{2(m-p)-2}{16}.
\]
A vertex of $J$ of degree $d\ge3$ is isolated with probability at most
$2^{\lfloor d/3\rfloor-d}\le\tfrac14$, by Lemma~\ref{lem:local}(c). The
components of the projection are its isolated vertices and its nonempty
components. Since $3p\le2m$,
\begin{equation}\label{eq:cubic-deficiency}
 \E\bigl(\kappa(P,U)-1\bigr)
 \le\frac p4+\frac34+\frac{m-p-1}8-1
 =\frac{m+p}8-\frac38
 \le\frac{5m}{24}-\frac38 .
\end{equation}
Moreover $m\le|E(G)|=\tfrac32n$, so $\tfrac38\ge\tfrac m{4n}$. Every edge of $G$
belongs to $U$ with probability $\tfrac12$, whence
\[
 L_U(P)=\frac m2+2\,\E\bigl(\kappa(P,U)-1\bigr)
 \le\Bigl(\frac12+\frac5{12}-\frac1{2n}\Bigr)m
 =\Bigl(\frac{11}{12}-\frac1{2n}\Bigr)m .
\]
Proposition~\ref{prop:test} with $w=\frac{11}{12}-\frac1{2n}$ proves the theorem.
\end{proof}

\subsection{Counting circuits: small cuts}\label{subsec:small-cuts}

We prove Lemma~\ref{lem:circuit-count} by induction on $N$. The proof occupies
Sections~\ref{subsec:small-cuts}--\ref{subsec:girth}. We call a cut
\emph{proper} if both of its shores have at least two vertices. In a cubic graph
$d(X)\equiv|X|\pmod2$, so the shores of a proper three-edge cut have at least
three vertices.

For $N=2$ the graph consists of three parallel edges. Its even sets are the
empty set and the three pairs, and $C(H)=\tfrac34$. Let $N\ge4$. Two vertices
joined by parallel edges would have at most two edges to the rest of the graph,
so $H$ is simple. For $N=4$ we have $H=K_4$. Its seven nonempty even sets are
four triangles and three circuits of length four, and $C(H)=\tfrac78$. Equality
holds in \eqref{eq:circuit-count} in both cases. From now on $N\ge6$.

\medskip
\noindent\textbf{Three-edge cuts.}
Suppose that $H$ has a proper cut $\delta(X)$ with three edges. Both shores are
connected, because every component of a shore has at least three edges leaving
it. Let $H_1$ and $H_2$ be obtained from $H$ by contracting $V\setminus X$ and
$X$, respectively, to a single vertex. They are cubic, loopless and
$3$-edge-connected. Their orders are smaller than $N$ and add up to $N+2$.

By Lemma~\ref{lem:contraction}, a uniform even set $U$ of $H$ projects to
uniform even sets of $H_1$ and $H_2$, and $U\cap\delta(X)$ is uniform among the
four even subsets of $\delta(X)$. If $U\cap\delta(X)=\varnothing$, every circuit
of $U$ lies in one shore and is a circuit of one of the projections. If two edges
of the cut are chosen, exactly one circuit of $U$ crosses the cut, and it
projects to a circuit of $H_1$ and to a circuit of $H_2$. This event has
probability $\tfrac34$. Therefore
\begin{equation}\label{eq:three-cut}
 C(H)=C(H_1)+C(H_2)-\frac34 ,
\end{equation}
and induction gives
$C(H)\le\frac32+\frac{N-2}{16}-\frac34$, which is \eqref{eq:circuit-count}.

We may now assume that every three-edge cut isolates a vertex. In particular
$H$ has no triangle, since the boundary of a triangle would be a proper
three-edge cut.

\medskip
\noindent\textbf{Four-edge cuts.}
Suppose that $\delta(X)$ is a cut with four edges whose shores both have at
least three vertices. By parity both have at least four. We record three
properties of the shore $X$; they hold for the other shore as well.

\emph{The four edges have distinct ends in $X$.} If $v\in X$ is incident with
two of them, then $\delta(X\setminus\{v\})$ is a proper cut with three edges. If
$v$ is incident with three, $\delta(X\setminus\{v\})$ has one edge.

\emph{The graph $H[X]$ is connected,} since two components would have at least
six edges leaving them.

\emph{The graph $H[X]$ is bridgeless.} If a bridge separates $X$ into $Y$ and
$Z$, then $d(Y)+d(Z)=4+2$, so $d(Y)=d(Z)=3$, and $Y$ is incident with two of the
four cut edges. Their ends are distinct, so $|Y|\ge2$ and $\delta(Y)$ is a
proper three-edge cut, a contradiction.

Replace $V\setminus X$ by two adjacent new vertices $y,z$, and attach two of
the four cut edges to $y$ and two to $z$. Call the resulting cubic graph $H_1$.
There are three ways to group the cut edges, and we shall choose one
later. In all cases $H_1$ is $3$-edge-connected. A cut with $y$ and $z$ on the
same side is a cut of $H$. A cut that separates $y$ from $z$ and splits $X$
contains $yz$ and at least two edges of the bridgeless graph $H[X]$. A cut that
separates $y$ from $z$ and does not split $X$ consists of the three edges at
$y$ or at $z$. Define $H_2$ in the same way from $V\setminus X$. The orders of
$H_1$ and $H_2$ are at most $N-2$ and add up to $N+4$.

Let $U$ and $U_1$ be uniform even sets of $H$ and $H_1$. Contracting $\{y,z\}$ and
$X$ in $H_1$, or $V\setminus X$ and $X$ in $H$, we see from
Lemma~\ref{lem:contraction} that the set $S$ of chosen edges of $\delta(X)$ is in
both cases uniform among the eight even subsets of $\delta(X)$. Given $S$, the
restrictions of $U$ and $U_1$ to $H[X]$ have the same distribution. Thus
circuits contained in $X$ have the same expected number in $H$ and in
$H_1$. It remains to compare the circuits that use edges of the cut.

If $S=\varnothing$, there are none in either graph. If $|S|=2$, there is one such
circuit in $H$, one in $H_1$ and one in $H_2$. Let $|S|=4$. The chosen
edges of $H[X]$ contain two disjoint paths that pair the four cut edges in one
of three ways. Let $u=(u_1,u_2,u_3)$ be the conditional probabilities of the
three pairings, and let $u'$ be the corresponding vector for $V\setminus X$. The
two shores are conditionally independent. There are two circuits through the
cut if the pairings agree and one otherwise, so their expected number in $H$ is
$1+u\cdot u'$. In $H_1$ the edge $yz$ is not chosen when $|S|=4$, and the new
vertices realize the pairing given by the grouping. Choose the grouping that
corresponds to a largest coordinate of $u$. Then the expected number in $H_1$ is
$1+\max_iu_i$. Treat $H_2$ in the same way. Altogether
\begin{equation}\label{eq:four-cut}
 C(H_1)+C(H_2)-C(H)
 =\frac68+\frac{1+\max_iu_i+\max_iu'_i-u\cdot u'}8\ \ge\ \frac78,
\end{equation}
because $u\cdot u'\le\max_iu_i$. By induction,
\[
 C(H)\le\frac32+\frac{(N+4)-4}{16}-\frac78=\frac34+\frac{N-2}{16}.
\]

From now on every cut with at most four edges has a shore with at most two
vertices.

\subsection{Counting circuits: short circuits}\label{subsec:short}

Let $B$ now be a shortest circuit of $H$, let $k$ be its length, and assume
$4\le k\le8$. It has no chord, so each of its vertices is incident with
exactly one edge outside $B$. We call these $k$ edges the \emph{exits} of $B$.

\medskip
\noindent\textbf{Deleting an edge.}
For an edge $f=xy$ of $B$ let $H_f$ be obtained from $H$ by deleting $f$ and
suppressing the two resulting vertices of degree two. The three neighbors of
$x$ are distinct and $k\ge4$, so $H_f$ is a loopless cubic graph of order $N-2$.

We claim that it is $3$-edge-connected. Suppose that $H_f$ has a cut with at most
two edges. Put each of $x$ and $y$ on the side of its remaining neighbor on
$B$. This gives a cut of $H-f$ with the same number of edges, and hence a
cut of $H$ with at most three edges. As $H$ is $3$-edge-connected, the latter
has exactly three edges and contains $f$. Then each shore contains an end of
$f$ and a vertex of $H_f$, so the cut is proper, a contradiction.

An even set of $H$ that avoids $f$ corresponds to an even set of $H_f$ with
the same number of circuits. Therefore $C(H_f)$ is the conditional expectation
of the number of circuits of $U$, given $f\notin U$.

\medskip
\noindent\textbf{The loss.}
Let $Z=U\setminus E(B)$. Given $Z$, there are exactly two possibilities for
$U\cap E(B)$. They are complementary in $E(B)$ and equally likely, since adding
$B$ exchanges them. For a given edge $f$ exactly one of them avoids $f$. Hence
conditioning on $f\notin U$ does not change the law of $Z$. Let the two
possibilities have $a$ and $k-a$ edges, and let $c_1$ and $c_2$ be the
numbers of circuits of the corresponding even sets. If $f$ is a uniformly random
edge of $B$, the possibility with $a$ edges avoids it with probability
$(k-a)/k$. So, given $Z$, the signed decrease in the expected number of circuits
is
\begin{equation}\label{eq:loss}
 \frac{c_1+c_2}2-\frac{(k-a)c_1+ac_2}k
 =\frac{(2a-k)(c_1-c_2)}{2k}.
\end{equation}

The number of exits in $Z$ is even. If it is zero, the two possibilities are
$E(B)$ and $\varnothing$, and \eqref{eq:loss} equals $\tfrac12$. Suppose it is
$2s>0$. The chosen exits divide $B$ into $2s$ arcs, and each of the two
possibilities consists of every second arc. Each circuit of $U$ that meets $B$
contains at least one of the $s$ chosen arcs, so there are between $1$ and $s$ of
them. The other circuits are the same in both cases. Hence
\eqref{eq:loss} is at most
\begin{equation}\label{eq:loss-bound}
 \frac{|k-2a|}{2k}(s-1).
\end{equation}

\medskip
\noindent\textbf{The exits.}
We show that $H-V(B)$ is connected. If it is not, one of its components $K$ has
at most $k/2\le4$ exits of $B$. By our assumption on small cuts $K$ has at
most two vertices. If $K$ is a single vertex, it has three neighbors on $B$,
two of them at distance at most $\lfloor k/3\rfloor$ along $B$. This gives a
circuit of length at most $\lfloor k/3\rfloor+2<k$. Otherwise $K$ consists of
two adjacent vertices with two neighbors each on $B$, and it has exactly four
exits. Then $k=8$, and the two neighbors of a vertex of $K$ are at distance at
most four along $B$. This gives a circuit of length at most six. Both cases are
impossible.

By Lemma~\ref{lem:local}(b) the set of chosen exits is now uniform among the
$2^{k-1}$ even subsets. We add the bound \eqref{eq:loss-bound} over all subsets
of size $2s$. Mark one of the $2s$ chosen exits, and list the lengths of the arcs
in cyclic order from there. There are $k$ positions for the mark, and the number
of ways in which the first, third, fifth, \dots\ arc have total length $a$ is
$\binom{a-1}{s-1}\binom{k-a-1}{s-1}$. Every subset is counted $2s$ times. The
sum is therefore
\[
 \frac{s-1}{4s}\sum_{a=s}^{k-s}
 \binom{a-1}{s-1}\binom{k-a-1}{s-1}\,|k-2a| .
\]
Table~\ref{tab:losses} lists these sums. For $2s=2$, and for $2s=8$ when $k=8$,
they vanish. The entry for $2s=0$ is the loss $\tfrac12$ of the empty subset.

\begin{table}[htbp]
\centering
\caption{Upper bounds on losses, summed over the even sets of exits.}
\label{tab:losses}
\begin{tabular}{c|ccc|cc}
$k$ & $2s=0$ & $2s=4$ & $2s=6$ & total & total$/2^{k-1}$\\ \hline
$4$ & $1/2$ & $0$   & --  & $1/2$  & $1/16$\rule{0pt}{2.6ex}\\
$5$ & $1/2$ & $1/2$ & --  & $1$    & $1/16$\\
$6$ & $1/2$ & $3/2$ & $0$ & $2$    & $1/16$\\
$7$ & $1/2$ & $9/2$ & $1$ & $6$    & $3/32$\\
$8$ & $1/2$ & $9$   & $4$ & $27/2$ & $27/256$
\end{tabular}
\end{table}

All entries of the last column are at most $\tfrac18$. Hence, by induction,
\[
 C(H)\le\frac1k\sum_{f\in E(B)}C(H_f)+\frac18
 \le\frac34+\frac{N-4}{16}+\frac2{16}=\frac34+\frac{N-2}{16}.
\]

\subsection{Counting circuits: girth at least nine}\label{subsec:girth}

It remains to treat graphs in which every circuit has length at least nine. Here
we bound $C(H)$ directly. Let $U$ be a uniform even set, and for a vertex $v$ and
$l\ge9$ let $p_l$ be the probability that $v$ lies on a circuit of $U$ of length
$l$. We suppress $v$ in the notation. Charging $1/l$ to each vertex of a circuit
of length $l$, we see that $C(H)$ is the sum of $\sum_lp_l/l$ over all vertices
$v$.

Let $D$ be a circuit of length $l$ with $9\le l\le14$. It has no chord, since a
chord would create a circuit of length at most $(l+2)/2\le8$. We claim that every
component $K$ of $H-V(D)$ is joined to $D$ by at least five edges. Otherwise $K$
has at most two vertices, by our assumption on small cuts. The edges from $K$ to
$D$ have distinct ends on $D$ because $D$ is chordless. If $K$ is a single
vertex, two of its three neighbors on $D$ are at distance at most four along
$D$, and we find a circuit of length at most six. If $K$ consists of two adjacent
vertices, four edges join it to $D$, and two of their ends on $D$ are at distance
at most three. They are joined through $K$ by a path of length at most three, and
again there is a circuit of length at most six. This proves the claim.

Hence $H-V(D)$ has $j\le\lfloor l/5\rfloor$ components. By
Lemma~\ref{lem:local}(b) no exit of $D$ is chosen with probability $2^{j-l}$. Given
this event, $U\cap E(D)$ is $\varnothing$ or $E(D)$ with equal probability, by
Lemma~\ref{lem:contraction}. So $D$ is a circuit of $U$ with probability
$2^{j-l-1}$.

At most $\tfrac12\cdot3\cdot2^{l-5}$ circuits of length $l$ pass through $v$.
Indeed, there are at most $3\cdot2^{l-5}$ paths of length $l-4$ starting at $v$.
Such a path extends to at most one circuit of length $l$, because two different
closing paths of length four would contain a circuit of length at most eight.
Each circuit through $v$ arises twice, once for each direction. Therefore
\[
 p_l\le3\cdot2^{l-6}\cdot2^{\lfloor l/5\rfloor-l-1}
 =3\cdot2^{\lfloor l/5\rfloor-7},
\]
which gives $p_9\le\tfrac3{64}$ and $p_l\le\tfrac3{32}$ for $10\le l\le14$.
Finally $H-v$ is connected, so $v$ is isolated in $U$ with probability
$\tfrac14$ and $\sum_lp_l=\tfrac34$. It follows that
\begin{align*}
 \sum_l\frac{p_l}l
 &\le\frac1{15}\sum_lp_l+\sum_{l=9}^{14}p_l\Bigl(\frac1l-\frac1{15}\Bigr)\\
 &\le\frac1{20}+\frac3{64}\Bigl(\frac19-\frac1{15}\Bigr)
   +\frac3{32}\sum_{l=10}^{14}\Bigl(\frac1l-\frac1{15}\Bigr)
 =\frac{116183}{1921920}<\frac1{16}.
\end{align*}
Summing over the vertices, we get $C(H)\le\tfrac N{16}<\tfrac34+\tfrac{N-2}{16}$.
This completes the proof of Lemma~\ref{lem:circuit-count}. \qed

\subsection{Prisms}\label{subsec:prisms}

We prove Proposition~\ref{prop:sharp}(a). Let $G=C_k\prism K_2$ with $k\ge3$.
This is a simple $3$-edge-connected cubic graph with $n=2k$ vertices and $3k$
edges. We call the $k$ copies of $K_2$ its columns. Consider $r$ consecutive
columns, where $2\le r\le k-1$. They induce a ladder, and the perimeter $Q$
of this ladder is a circuit. Four edges leave the ladder. The ladder and its
complement are connected, so none of the four edges belongs to $U$ with
probability $2^{1-4}=\tfrac18$. Given this event, $U$ restricts to a uniform
even set of the ladder, whose cycle space has dimension
$(3r-2)-2r+1=r-1$. Hence $Q$ is a circuit of $U$ with probability
$\tfrac18\cdot2^{1-r}=2^{-r-2}$; see Figure~\ref{fig:prism-split-k5}. There are $k$
choices of the columns for each $r$, and different choices give different
circuits. So
\[
 C(G)\ge k\sum_{r=2}^{k-1}2^{-r-2}=\frac k8-k\,2^{-k-1}.
\]

\begin{figure}[tbp]
\centering
\begin{tikzpicture}[
 x=.079\linewidth,y=.94cm,line cap=round,line join=round,font=\small,
 ink/.style={draw=black!63,line width=.6pt},
 selected/.style={draw=teal!68!black,line width=1.4pt},
 exit/.style={draw=black!75,dash pattern=on 2pt off 2pt,line width=.65pt}]
 \begin{scope}[shift={(-3,0)}]
   \node at (0,2.66) {(a) \enspace Prism on eight columns};
   \foreach \i in {0,...,7}{
     \coordinate (u\i) at ({157.5-45*\i}:2.13);
     \coordinate (v\i) at ({157.5-45*\i}:1.09);
     \draw[ink] (u\i)--(v\i);
   }
   \foreach \v in {u,v}{
     \draw[ink] (\v4)--(\v5)--(\v6)--(\v7);
     \draw[exit] (\v7)--(\v0) (\v3)--(\v4);
     \draw[selected] (\v0)--(\v1)--(\v2)--(\v3);
   }
   \draw[selected] (u0)--(v0) (u3)--(v3);
   \foreach \i in {0,...,7}{
     \fill (u\i) circle (2pt);
     \fill (v\i) circle (2pt);
   }
   \node at (0,-2.55) {$r=4,\qquad 2^{-r-2}=1/64$};
 \end{scope}
 \draw[black!25] (0,-2.76)--(0,2.83);
 \begin{scope}[shift={(3,0)}]
   \node at (0,2.66) {(b) \enspace Splitting a vertex of $K_5$};
   \coordinate (s) at (-2.36,0);
   \coordinate (t) at (2.36,0);
   \coordinate (a) at (-1.04,1.36);
   \coordinate (b) at (-1.04,-1.36);
   \coordinate (c) at (1.04,1.36);
   \coordinate (d) at (1.04,-1.36);
   \draw[ink] (s)--(b)--(d) (a)--(c)--(t) (a)--(d);
   \draw[selected,preaction={draw=white,line width=3.8pt}] (b)--(c);
   \draw[selected] (s)--(a)--(b) (c)--(d)--(t);
   \foreach \v in {a,b,c,d}{
     \fill (\v) circle (2.2pt);
   }
   \foreach \v in {a,c} \node[above=2pt] at (\v) {$\v$};
   \foreach \v in {b,d} \node[below=2pt] at (\v) {$\v$};
   \foreach \v in {s,t}{
     \draw[fill=white,line width=.95pt] (\v) circle (3pt);
     \node[above=3pt] at (\v) {$\v$};
   }
   \node at (0,-2.55) {$s\,a\,b\,c\,d\,t$};
 \end{scope}
\end{tikzpicture}
\caption{Two tests for uniform sampling. In (a), on the prism over $C_k$, $k\ge3$,
the perimeter of $r$ consecutive columns, $2\le r<k$, occurs as a
component with probability $2^{-r-2}$. Its four exits are dashed.
Counting these components gives the asymptotic $11/8$ obstruction for
uniform even sampling with doubled completion. In (b) all ten edges
have $x_e=1/2$, and the bold path is one possible $\{s,t\}$-join.}
\label{fig:prism-split-k5}
\end{figure}

Each vertex is isolated with probability $\tfrac14$. For the partition of $V(G)$
into single vertices we obtain
\[
 \E\bigl(\kappa(U)-1\bigr)\ge\frac{2k}4+\frac k8-k\,2^{-k-1}-1 .
\]
If $\one_U+2\cdot\one_D$ is a tour, then $|D|\ge\kappa(U)-1$. Its expected total
multiplicity is thus at least
\[
 \frac{3k}2+\frac{5k}4-k\,2^{-k}-2 ,
\]
and division by $3k$ gives the bound in Proposition~\ref{prop:sharp}(a). In
particular the coefficient $\tfrac1{16}$ in Lemma~\ref{lem:circuit-count} is best
possible, since $k/8=n/16$. For $k\ge4$ the prisms have no proper three-edge
cuts, so excluding such cuts does not improve it. \qed

\subsection{Prescribed odd vertices}\label{subsec:all-T}

The same bound on edge loads holds when the set of odd vertices is prescribed.
For $T\subseteq V$ of even size, a \emph{$T$-tour} is a connected spanning
multiset of edges whose vertices of odd degree are exactly those of $T$.

\begin{lemma}\label{lem:subcubic}
Let $H$ be a connected graph of maximum degree at most three and let $T$ be a
set of vertices of even size. If $A$ is uniform on $\join_T(H)$ and $U$ is
uniform on $\cyc(H)$, then $\E\kappa(A)\le\E\kappa(U)$.
\end{lemma}

\begin{proof}
For $F\subseteq E(H)$ let $\nu(F)=|F|-|V(H)|+\kappa(F)$ be the dimension of the
cycle space of $(V(H),F)$, and let $N(F)$ be the number of circuits contained in
$F$. The fundamental circuits of a spanning forest are distinct, so
$N(F)\ge\nu(F)$. Equality holds for $F=U$, because the nonempty components of an
even set of $H$ are circuits.

Let $B$ be a circuit. Deleting $E(B)$ maps the $T$-joins that contain $B$
bijectively to the $T$-joins of $H-E(B)$. Their number is zero or equal to the
number of even sets of $H-E(B)$. Since $|\join_T(H)|=|\cyc(H)|$, it follows that
$\Pr(B\subseteq A)\le\Pr(B\subseteq U)$, and summation over $B$ gives
$\E N(A)\le\E N(U)$. An edge that is not a bridge has probability $\tfrac12$ in
both laws, and a bridge never belongs to $U$. So $\E|A|\ge\E|U|$, and
\[
 \E\kappa(A)=|V(H)|-\E|A|+\E\nu(A)
 \le|V(H)|-\E|U|+\E N(U)=\E\kappa(U).\qedhere
\]
\end{proof}

\begin{corollary}\label{cor:all-T}
Let $G$ be a simple $3$-edge-connected cubic graph with $n$ vertices and let
$T\subseteq V(G)$ have even size. There is a random $T$-tour
$W=\one_A+2\cdot\one_D$, with $A$ a uniform $T$-join and all multiplicities at
most two, such that
\[
 \E W_e\le\frac{11}{12}-\frac1{2n}
 =\Bigl(\frac{11}8-\frac3{4n}\Bigr)\cdot\frac23
 \qquad\text{for every edge }e .
\]
\end{corollary}

\begin{proof}
Let $P$ be a connected partition of $V(G)$ with $p\ge2$ parts, let $J=G/P$ and
let $m$ be the number of edges of $J$. By Lemma~\ref{lem:contraction} the
projection of $A$ is a uniform $T/P$-join of $J$. Take the cubic graph $H$ of
order $N=2(m-p)$ from Lemma~\ref{lem:expansion}, whose vertex set has a
connected partition $P'$ with $H/P'=J$. Distinguish one vertex in each part of
$P'$, and let $T'$ consist of the distinguished vertices of the parts that
belong to $T/P$. If $A'$ is a uniform $T'$-join of $H$, its projection to $J$ has
the same law as that of $A$. By Lemmas~\ref{lem:subcubic}
and~\ref{lem:circuit-count},
\[
 \E\kappa(A')\le C(H)+\frac N4\le\frac{5N}{16}+\frac58 ,
\]
because every vertex of $H$ is isolated in a uniform even set with
probability~$\tfrac14$.

The $N-p$ vertices that are not distinguished have even degree in $A'$ and
connected complement in $H$, so each of them is isolated in $A'$ with probability
$\tfrac14$ as well, by Lemma~\ref{lem:contraction}. Let $I$ be the random set of
these isolated vertices. Each component of the projection of $A'$ to $J$ contains
the image of a distinguished vertex, hence the image of a component of $A'$ that
is not a vertex of $I$. No component of $A'$ meets two components of the
projection. Therefore
\[
 \kappa(P',A')\le\kappa(A')-|I|
\]
in every outcome, even if several vertices of $I$ lie in the same part. Since
$\E|I|=\tfrac14(N-p)$, taking expectations gives
\[
 \E\bigl(\kappa(P,A)-1\bigr)\le\frac{5N}{16}-\frac38-\frac{N-p}4
 =\frac{m+p}8-\frac38 .
\]
This is the bound in \eqref{eq:cubic-deficiency}. The rest of the proof of
Theorem~\ref{thm:cubic-uniform} applies without change, since every edge of $G$
belongs to $A$ with probability $\tfrac12$.
\end{proof}

Corollary~\ref{cor:all-T} bounds the expected load on each edge. For
$T\ne\varnothing$ it is not a statement about an integrality gap, since we do not
claim that $\tfrac23\one_E$ is an optimal solution of a relaxation for $T$-tours.

\section{Quartic atoms}\label{sec:quartic}

As before, a cut is \emph{proper} if both of its shores have at least two
vertices. A \emph{quartic atom} is a simple connected $4$-regular graph with at
least five vertices in which every proper cut has at least six edges. All cuts of a $4$-regular graph are even, so a connected simple
$4$-regular graph is an atom exactly when it is $4$-edge-connected and has no
proper four-edge cut.

Atoms are the supports of the points in Theorem~\ref{thm:quartic}. Let $n\ge5$,
let $x\in\sep(n)$ be a half-integral degree-cut point, and let $H$ have $2x_e$
copies of each edge $e$. Then $H$ is $4$-regular, and $d_H(X)=2x(\delta(X))$ is
even, at least $4$, and greater than $4$ for proper cuts. An edge with
$x_e=1$ would give $x(\delta(\{u,v\}))=2$ for its ends $u,v$. So $H$ is simple
and $x=\tfrac12\one_{E(H)}$. By Proposition~\ref{prop:test}, applied with
$w=\frac{11}{16}-\frac5{16n}$, Theorem~\ref{thm:quartic} follows from
the following statement.

\begin{theorem}\label{thm:atom-test}
Let $H$ be a quartic atom of order $n$ and let $U$ be a uniform even set. For
every connected partition $P$ of $V(H)$ with at least two parts,
\begin{equation}\label{eq:atom-deficiency}
 \E\bigl(\kappa(P,U)-1\bigr)
 \le\Bigl(\frac3{32}-\frac5{32n}\Bigr)|\delta P| .
\end{equation}
Equivalently, $L_U(P)\le\bigl(\frac{11}{16}-\frac5{16n}\bigr)|\delta P|$.
\end{theorem}

The two forms agree because every edge lies in $U$ with probability $\tfrac12$.
As in the cubic case we first bound the number of nonempty components, this time
through the deletion of a single edge.

\subsection{Deleting one edge}

\begin{lemma}\label{lem:delete}
Let $G$ be a connected loopless multigraph and let $xy$ be an edge without
parallel copies. Suppose that $R=G-\{x,y\}$ is nonempty and connected and that
$x$ and $y$ are incident with $a\ge1$ and $b\ge1$ edges, respectively, other than
$xy$. Then
\begin{equation}\label{eq:delete}
 C(G)\le C(G-xy)+2^{1-a-b}.
\end{equation}
\end{lemma}

\begin{proof}
Let $\Sigma$ be the space of all $Z\subseteq E(G)\setminus\{xy\}$ that have even
degree at every vertex of $R$. Summing these degrees shows that the number of
edges of $Z$ between $\{x,y\}$ and $R$ is even, so $x$ and $y$ have the same
parity in $Z$. Hence $U\mapsto U\setminus\{xy\}$ is an isomorphism from
$\cyc(G)$ to $\Sigma$. Let $\Sigma'=\cyc(G-xy)$. This is the subspace of all
$Z\in\Sigma$ that have even degree at $x$. It has index exactly two: since
$a,b\ge1$ and $R$ is connected, there is a path from $x$ to $y$ through $R$, and
its edge set lies in $\Sigma$ but not in $\Sigma'$.

We compare uniform elements of $\Sigma$ and $\Sigma'$, and treat nonempty
components inside $R$ separately from those that contain $x$ or $y$.

Let $K$ be the edge set of a nonempty connected even subgraph of $R$. It is the
edge set of a component of $U$ exactly when $Z$ contains $K$ and no other edge
incident with a vertex of $K$. Note that $K\in\Sigma'$. The elements $Z\in\Sigma$
with this property form a coset $K+\Sigma_K$ of a subspace $\Sigma_K$, and those
in $\Sigma'$ form the coset $K+(\Sigma_K\cap\Sigma')$. Since
\[
 \frac{|\Sigma_K|}{|\Sigma_K\cap\Sigma'|}
 =\frac{|\Sigma_K+\Sigma'|}{|\Sigma'|}\le\frac{|\Sigma|}{|\Sigma'|},
\]
the probability of the event under $\Sigma'$ is at least its probability under
$\Sigma$. Summing over $K$, we conclude that the expected number of nonempty
components inside $R$ is at least as large in $G-xy$ as in $G$.

Now consider the nonempty components containing $x$ or $y$. Call the edges
between $\{x,y\}$ and $R$ ports. If no port is chosen, then $xy\notin U$ and there
is no such component. Otherwise there are one or two. If there are two, $x$ and
$y$ lie in different components, so $xy\notin U$ and $Z\in\Sigma'$. Let $q$ be the
probability of this event under $\Sigma'$. Its probability under $\Sigma$ is
$q/2$. By Lemma~\ref{lem:contraction}, applied to the connected sets $\{x,y\}$
and $V(R)$ in $G$ and to $\{x\}$, $\{y\}$, $V(R)$ in $G-xy$, no port is chosen
with probability $2^{1-a-b}$ under $\Sigma$ and $2^{2-a-b}$ under $\Sigma'$. The
expected numbers of the components in question are therefore
\[
 1-2^{1-a-b}+\tfrac q2\quad\text{in }G,\qquad
 1-2^{2-a-b}+q\quad\text{in }G-xy .
\]
The first exceeds the second by at most $2^{1-a-b}$.
\end{proof}

We shall also use that suppressing a vertex of degree two with two distinct
neighbors does not change $C$. In an atom $H$ the graph $H-\{u,v\}$ is connected
for every edge $uv$, since each of its components would have at least four of the
six edges leaving $\{u,v\}$. The lemma with $a=b=3$ gives
\begin{equation}\label{eq:delete33}
 C(H)\le C(H-uv)+\tfrac1{32}.
\end{equation}

\subsection{Smoothing a vertex}

Let $v$ be a vertex of an atom $H$ of order at least six. A \emph{smoothing} at
$v$ deletes $v$ and joins its four neighbors by two disjoint new edges.
There are three smoothings at $v$. One of them is \emph{admissible} if the
result is an atom.

\begin{lemma}\label{lem:twin}
If no smoothing at $v$ is admissible, then $v$ has a neighbor $t$ that is
adjacent to the other three neighbors of $v$.
\end{lemma}

\begin{proof}
Let $R=H-v$, and call the neighbors of $v$ terminals. A smoothing produces a
$4$-regular graph of order at least five. If all its proper cuts have
at least six edges, it is simple and connected, since a parallel pair and a
union of components both give proper cuts with at most four edges.
So a smoothing that is not admissible has a proper cut with at most four
edges. Let $Y$ be a shore of such a cut, let $e_R(Y)$ be the number of edges of
$R$ leaving $Y$, and let $\tau$ be the number of terminals in $Y$. In $H$ we have
$d(Y)=e_R(Y)+\tau\ge6$ and $d(V(R)\setminus Y)=e_R(Y)+4-\tau\ge6$. As
$e_R(Y)\le4$, this forces $\tau=2$ and $e_R(Y)=4$, and no new edge crosses the cut.
Thus $Y$ contains both ends of one of the new edges and neither end of the other.

Suppose now that no smoothing at $v$ is admissible. Fix a terminal $t_0$. For the
three smoothings we obtain sets $Y_1,Y_2,Y_3$ as above, and we may assume that
$t_0\notin Y_i$ for each $i$. Label a vertex $z$ of $R$ by the vector in
$\{0,1\}^3$ whose $i$th coordinate is $1$ if and only if $z\in Y_i$. The
terminal $t_0$ is labeled $000$. The other terminals are labeled $011$, $101$
and $110$, because $Y_i$ contains exactly the two terminals that are not joined to
$t_0$ in the $i$th smoothing. Count each edge of $R$ with the Hamming
distance of the labels of its ends. The total is
\[
 e_R(Y_1)+e_R(Y_2)+e_R(Y_3)=12 .
\]

For a label $\sigma$ let $X_\sigma$ be the set of vertices labeled $\sigma$. If
$\sigma$ has an even number of ones, $X_\sigma$ contains exactly one terminal,
so $d(X_\sigma)-1$ edges of $R$ leave $X_\sigma$. This number is $3$ if
$X_\sigma$ is a single vertex and at least $5$ otherwise. We add these numbers
over the four even labels. An edge between two of the four sets is counted
twice and has Hamming distance two. An edge leaving such a set to a set with an
odd label is counted once and has distance at least one. Hence
the sum is at most $12$. It is also at least $4\cdot3$. So equality holds
throughout. Each $X_\sigma$ with $\sigma$ even is a single terminal, no edge
joins two different sets with odd labels, and every edge between a terminal
and a set with an odd label $\sigma$ has distance one.

Let $X_\sigma\ne\varnothing$ with $\sigma$ odd. All edges leaving $X_\sigma$ go to
terminals whose labels are at distance one from $\sigma$. There are three such
terminals. The fourth, whose label is complementary to $\sigma$, has no
neighbor in $X_\sigma$. As $H$ is simple and $4$-regular, $X_\sigma$ is not a
single vertex, and therefore $d(X_\sigma)\ge6$. The terminals send
only $12$ edge ends into $R$, so at most two of the sets with odd labels are
nonempty.

If all of them are empty, $H$ has order five, contrary to assumption. Suppose
two are nonempty, say $X$ and $X'$. Then $d(X)=d(X')=6$ and there are no edges
between terminals. The terminal $t$ that has no neighbor in $X$ sends its three
edges in $R$ to $X'$, and $d(X'\cup\{t\})=6-3+1=4$. This is a proper cut of $H$, a
contradiction. So exactly one set $X_\sigma$ with odd $\sigma$ is nonempty. The
terminal that has no neighbor in it is adjacent to $v$ and to the three other
terminals.
\end{proof}

\begin{lemma}\label{lem:exceptional}
Let $uv$ be an edge of an atom $H$ of order $n\ge6$ such that no smoothing at
$u$ and no smoothing at $v$ is admissible. Then $u$ and $v$ have three common
neighbors, no two of which are adjacent. Deleting $u$ and $v$ and
joining these three vertices by a triangle produces an atom $H'$ of order $n-2$
with
\begin{equation}\label{eq:exceptional}
 C(H-uv)\le C(H')+\tfrac1{16}.
\end{equation}
\end{lemma}

\begin{proof}
\emph{Structure.}
An atom of order at least six contains no $K_4$, since four mutually adjacent
vertices would have only four edges leaving them. For a vertex $z$ let $N[z]$
consist of $z$ and its neighbors. By Lemma~\ref{lem:twin} there are a
neighbor $u'$ of $u$ with $N[u']=N[u]$ and a neighbor $v'$ of $v$ with
$N[v']=N[v]$. We show that $N[u]=N[v]$. This is clear if $u'=v$, $v'=u$ or
$u'=v'$. Otherwise $u,u',v,v'$ are four different vertices. Here $u'$ is adjacent
to $v$ because $v\in N[u]=N[u']$, and $v'$ is adjacent to $u$ and $u'$ because
both belong to $N[v]=N[v']$. The four vertices form a $K_4$, which is
impossible. So $N[u]=N[v]$, and $u$ and $v$ have three common neighbors
$a_1,a_2,a_3$. No two of these are adjacent, since together with $u$ and $v$
they would form a $K_4$.

\emph{The new graph.}
Let $R=H-\{u,v,a_1,a_2,a_3\}$. Each $a_i$ is joined to $R$ by two edges, which
we call its ports. Thus six edges leave $R$. In particular $R$ is nonempty, and it
is connected, since each component has at least four edges leaving it. A single
vertex has only four, so $R$ has at least two vertices and $n-2\ge5$. The graph
$H'$ is simple and $4$-regular. Consider a proper cut of $H'$. If
$a_1,a_2,a_3$ are on one side, put $u$ and $v$ on that side. We get a proper
cut of $H$ with the same number of edges. If one $a_i$ is separated from the
other two, two edges of the triangle cross. Put $u$ and $v$ on the side of the
other two. Then the two edges $ua_i$ and $va_i$ cross, and again we have a proper
cut of $H$ of the same size. So $H'$ is an atom.

\emph{Comparison.}
The graphs $H-uv$ and $H'$ consist of the same graph $M$, formed by $R$, the
vertices $a_1,a_2,a_3$ and the six ports, together with a gadget on
$a_1,a_2,a_3$. The gadget is the complete bipartite graph with sides $\{u,v\}$
and $\{a_1,a_2,a_3\}$ in the first case and a triangle in the second. Take a
uniform even set of either graph and let $Z$ be its intersection with $M$. The
set $Z$ can be any subset of $E(M)$ with even degree at every vertex of $R$. Then
the number of $a_i$ of odd degree in $Z$ is $0$ or $2$. The remaining edges form a
join in the gadget with these odd vertices, and the number of joins does not
depend on $Z$. By Lemma~\ref{lem:routing} there are four joins in the bipartite
gadget and two in the triangle. So $Z$ is uniform and has the same law in both
graphs. Given $Z$, the join is uniform.

Components inside $R$ depend only on $Z$. We compare the expected numbers, given
$Z$, of nonempty components that meet the gadget. By Lemma~\ref{lem:contraction}
the set of chosen ports is uniform among the $32$ even subsets of the six ports.
We classify these subsets by the numbers of chosen ports at the three
vertices $a_i$. Suppose that the vertices $a_i$ with chosen ports lie in $k$
different components of $Z$. The two odd vertices, if there are any, lie in the
same component of $Z$ by parity.

If $Z$ has no odd vertex among the $a_i$, the joins in the triangle are
$\varnothing$ and the whole triangle. The joins in the bipartite gadget are
$\varnothing$ and the three circuits of length four, each of which passes through
$u$, $v$ and two of the $a_i$. If $a_i$ and $a_j$ are odd and $a_h$ is not, the
triangle has the joins $\{a_ia_j\}$ and $\{a_ia_h,a_ha_j\}$. In the bipartite
gadget two joins are paths of length two from $a_i$ to $a_j$, and two are paths
of length four that also pass through $a_h$. The expected numbers of nonempty
components meeting the gadget are as follows.
\begin{center}
\begin{tabular}{c|c|cc|c}
chosen ports & subsets & triangle & bipartite & increase\\ \hline
$0,0,0$ & $1$  & $1/2$ & $3/4$ & $1/4$\rule{0pt}{2.6ex}\\
$2,0,0$ & $3$  & $1$ & $5/4$ & $1/4$\\
$1,1,0$ & $12$ & $1$ & $1$ & $0$\\
$2,2,0$ & $3$  & $(k+1)/2$ & $(3k+1)/4$ & $(k-1)/4\le1/4$\\
$2,1,1$ & $12$ & $(k+1)/2$ & $(k+1)/2$ & $0$\\
$2,2,2$ & $1$  & $(k+1)/2$ & $1,\ 3/2,\ 9/4$ for $k=1,2,3$ & $\le1/4$
\end{tabular}
\end{center}
In the second row the only join that adds a component is the circuit
through the two vertices without chosen ports. In the fourth row, of the three
circuits of the bipartite gadget only the one through the two vertices with
chosen ports can merge their components. In the last row the whole
triangle merges everything. A circuit of the bipartite gadget merges the
components of two of the $a_i$. For $k=2$ it reduces the number of
components in two cases out of three, so the mean is
$\tfrac14(2+2+1+1)=\tfrac32$. For $k=3$ it always does, and the mean is
$\tfrac14(3+2+2+2)=\tfrac94$.

The mean increase from the triangle to the bipartite gadget is at most
$\tfrac1{32}(1+3+3+1)\cdot\tfrac14=\tfrac1{16}$.
\end{proof}

\begin{lemma}\label{lem:quartic-count}
For every atom $H$ of order $n$ and every edge $e$ of $H$,
\begin{equation}\label{eq:quartic-count}
 C(H-e)\le\frac n{16}+\frac{21}{32},\qquad
 C(H)\le\frac n{16}+\frac{11}{16}.
\end{equation}
\end{lemma}

\begin{proof}
The second inequality follows from the first by \eqref{eq:delete33}. We prove
the first by induction on $n$. For $n=5$ we have $H=K_5$. Two nonempty even
sets without a common vertex would need six vertices, so every nonempty even
set of $K_5-e$ has one nonempty component. The cycle space of $K_5-e$ has
dimension $9-5+1=5$, and $C(K_5-e)=\tfrac{31}{32}$. This is the asserted bound.

Let $n\ge6$ and $e=uv$. Suppose that some smoothing at $u$ is admissible. Let $x$
be the neighbor of $u$ that it joins to $v$, and let $y,z$ be the other two
neighbors. Apply Lemma~\ref{lem:delete} to the edge $ux$ of $H-uv$. The graph
$H-\{u,x\}$ is connected, $u$ is incident with $a=2$ further edges and $x$ with
$b=3$. Hence
\[
 C(H-uv)\le C(H-uv-ux)+\tfrac1{16}.
\]
In $H-uv-ux$ the vertex $u$ has degree two and distinct neighbors $y,z$.
Suppressing it yields the smoothed atom, which has order $n-1$, without its new
edge $vx$. By induction
\[
 C(H-uv)\le\frac{n-1}{16}+\frac{21}{32}+\frac1{16}=\frac n{16}+\frac{21}{32}.
\]
The case of an admissible smoothing at $v$ is the same. If there is none at
either end, Lemma~\ref{lem:exceptional} and the second inequality for $H'$ give
\[
 C(H-uv)\le\frac{n-2}{16}+\frac{11}{16}+\frac1{16}
 =\frac n{16}+\frac{20}{32}.\qedhere
\]
\end{proof}

\subsection{Quotients of atoms}

Quotients of an atom can have vertices of large degree. We expand them.

\begin{lemma}[Lov\'asz~\cite{Lovasz1976}]\label{lem:splitting}
Let $J$ be a loopless multigraph with all degrees even, let $v$ be a vertex, and
put $R=V(J)\setminus\{v\}$. Suppose that $d(X)\ge4$ for every nonempty proper
subset $X$ of $R$. Then the edges at $v$ can be grouped into pairs such that the
following holds. If $v$ is deleted and for each pair the two ends in $R$ are
joined by a new edge, then every cut of the resulting graph on $R$ has at least
four edges.
\end{lemma}

\begin{proof}
We choose the pairs one at a time, replacing the two edges $va,vb$ of a pair by
an edge $ab$, or by nothing if $a=b$. All degrees remain even. For $X\subseteq R$
the number $d(X)$ decreases by two if $a,b\in X$ and does not change otherwise.
It is enough to find, for a given edge $va$, a second edge $vb$ such that
$d(X)\ge4$ remains true for all nonempty proper subsets $X$ of $R$. Call such
a set $X$ tight if $d(X)=4$. The choice of $vb$ fails only if some tight set
contains $a$ and $b$.

If no tight set contains $a$, any other edge at $v$ will do. Otherwise let
$X$ be a maximal tight set containing $a$. Not all edges at $v$ end in $X$, since
otherwise $d(R\setminus X)=d(X)-d(v)<4$. Let $vb$ be an edge with $b\notin X$, and
suppose that a tight set $Y$ contains $a$ and $b$. By the maximality of $X$,
neither of $X$ and $Y$ contains the other. The edge $va$ joins $X\cap Y$ to the
complement of $X\cup Y$, so
\[
 8=d(X)+d(Y)\ge d(X\setminus Y)+d(Y\setminus X)+2\ge4+4+2,
\]
a contradiction. When no edges are left at $v$, the numbers $d(X)$ are the cut
sizes in the graph on $R$.
\end{proof}

\begin{lemma}\label{lem:quartic-expansion}
Let $P$ be a connected partition of an atom $H$ with at least three parts and let
$J=H/P$. Let $s$ be the number of vertices of $J$ of degree four and let
$d_1,\dots,d_h$ be the other degrees. Then $d_i\ge6$ for all $i$, and $J$ is
obtained from an atom of order
\[
 s+\tfrac12(d_1+\dots+d_h)
\]
by contracting the parts of a connected partition.
\end{lemma}

\begin{proof}
All degrees of $J$ are even and all its cuts are cuts of $H$. Hence $J$
has the following property.
\begin{equation}\label{eq:singleton-cuts}
 \parbox{.82\linewidth}{Every cut has at least four edges, and every cut with
 exactly four edges has a shore consisting of one vertex of degree four.}
\end{equation}
Let $v$ be a vertex of degree $d\ge6$, let $R$ be the set of the other vertices,
and pair the edges at $v$ as in Lemma~\ref{lem:splitting}. Replace $v$ by a
circuit $Q$ of length $d/2\ge3$, and attach the two edges of each pair to one
vertex of $Q$, using every vertex of $Q$ for one pair. The new vertices have
degree four. We show that \eqref{eq:singleton-cuts} still holds.

A cut that does not split $Q$ is a cut of the old graph, and if it has four edges
its shore of one vertex is not $v$. Next, let a cut split both $Q$ and $R$. At
least two edges of $Q$ cross. The other crossing edges are at least as many as in
the cut induced on $R$ in the graph of Lemma~\ref{lem:splitting}. Indeed, if the
two ends of a pair are separated, one of the two edges of the pair crosses. So
the cut has at least six edges. Finally, let a cut split $Q$ but not $R$, and let
$k$ vertices of $Q$ lie on the side opposite to $R$. Then $2k$ edges
between $Q$ and $R$ cross and at least two edges of $Q$. The total is at least
$2k+2$, which exceeds four unless $k=1$.

Treat all vertices of degree at least six in this way. The result is a $4$-regular
multigraph $H^*$ with property \eqref{eq:singleton-cuts}, of order
$s+\frac12\sum d_i$. The order is at least five. If $h=0$, then all parts
of $P$ are single vertices and $H^*=H$. If $h=1$, then $s\ge2$ and the order is at
least $2+3$. If $h\ge2$, it is at least six. Proper cuts of $H^*$ have at
least six edges. Two parallel edges would give a proper cut with at most four, so
$H^*$ is simple, and it is an atom. Contracting the circuits $Q$ yields $J$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:atom-test}]
Let $J=H/P$, let $p$ be the number of its vertices and $m=|\delta P|$ the
number of its edges. The projection of $U$ is uniform on $\cyc(J)$. Put
$\beta=\frac3{32}-\frac5{32n}$ and note that $\beta\ge\frac1{16}$, since $n\ge5$.

If $p=2$, the graph $J$ consists of $m\ge4$ parallel edges, and $\kappa(P,U)-1$ is
$1$ if no edge is chosen and $0$ otherwise. Its expectation is
$2^{1-m}\le\tfrac18<\tfrac4{16}\le\beta m$.

Let $p\ge3$, and let $s$ and $d_1,\dots,d_h$ be as in
Lemma~\ref{lem:quartic-expansion}. By Lemmas~\ref{lem:monotone},
\ref{lem:quartic-count} and~\ref{lem:quartic-expansion},
\[
 C(J)\le\frac s{16}+\sum_{i=1}^h\frac{d_i}{32}+\frac{11}{16}.
\]
By Lemma~\ref{lem:local}(c) a vertex of degree $d$ is isolated with probability at
most $2^{\lfloor d/4\rfloor-d}$. This is $\tfrac18$ for $d=4$ and at most
$\tfrac1{32}$ for $d\ge6$. Therefore
\[
 \E\bigl(\kappa(P,U)-1\bigr)
 \le\frac{3s}{16}+\sum_{i=1}^h\frac{d_i+1}{32}-\frac5{16}
 \le\frac3{64}\Bigl(4s+\sum_{i=1}^hd_i\Bigr)-\frac5{16}
 =\frac{3m}{32}-\frac5{16}.
\]
The second inequality uses $2(d_i+1)\le3d_i$. Finally $m\le|E(H)|=2n$ gives
$\frac5{16}\ge\frac{5m}{32n}$, and \eqref{eq:atom-deficiency} follows.
\end{proof}

This proves Theorem~\ref{thm:quartic}. The bound $\frac{3m}{32}-\frac5{16}$ is not
valid for $p=2$ and $m=4$, which is why two parts were treated separately.

\subsection{Squares of circuits}\label{subsec:squares}

We prove Proposition~\ref{prop:sharp}(b). Let $n\ge7$ and $G=C_n^2$. Call the
edges $\{i,i+1\}$ and $\{i,i+2\}$ short and long, respectively.

First, $G$ is an atom. Let $X$ be a shore of a proper cut. The number of short
edges in the cut is even and positive. If it is two, $X$ and its complement are
intervals with at least two vertices each, and four long edges cross. If it is
four, at least two long edges cross. Indeed the long edges form one or two
circuits, so an even number cross. If none did, membership in $X$ would be
invariant under $i\mapsto i+2$, so $n$ would be even, $X$ would consist of
the vertices of one parity, and all $n\ge8$ short edges would cross. If at least
six short edges cross, there is nothing to prove.

Let $x_i$ and $y_i$ be the indicators of the events that the long edge
$\{i,i+2\}$ and the short edge $\{i,i+1\}$ belong to an even set. Three edges pass
over the gap between $i$ and $i+1$, namely $\{i,i+1\}$, $\{i-1,i+1\}$ and
$\{i,i+2\}$. The parity condition at $i$ says that
$y_{i-1}+x_{i-2}+x_{i-1}=y_i+x_{i-1}+x_i$ modulo $2$. In other words, the
number of chosen edges over a gap has the same parity $z$ for all gaps. So a
uniform even set is given by independent fair bits $x_0,\dots,x_{n-1}$ and $z$ and
the rule
\[
 y_i\equiv z+x_{i-1}+x_i\pmod 2 .
\]

Let $z=0$. We say that $i$ is a \emph{start} if $x_{i-2}=x_{i-1}=0$ and $x_i=1$.
In that case $y_{i-1}=0$, so no chosen edge passes over the gap between $i-1$ and
$i$. The long edge $\{i,i+2\}$ is chosen. Suppose that there are $g\ge2$ starts.
The gaps preceding them divide the vertices into $g$ intervals. No chosen edge
joins different intervals, and the interval beginning at a start $i$ contains
both ends of the chosen edge $\{i,i+2\}$. Hence there are at least $g$ nonempty components. This
is also true for $g\le1$. Since $z=0$ has probability $\tfrac12$ and each
$i$ is then a start with probability $\tfrac18$, we get $C(G)\ge\tfrac n{16}$.

Every vertex is isolated with probability $\tfrac18$, by
Lemma~\ref{lem:local}(b) and the connectedness of $G-i$. Hence
$\E(\kappa(U)-1)\ge\frac n8+\frac n{16}-1$, and a tour $\one_U+2\cdot\one_D$ has
expected total multiplicity at least $n+\frac{3n}8-2$. Division by the number $2n$
of edges gives $\frac{11}{16}-\frac1n$. \qed

\section{Paths}\label{sec:path}

Let $x$ be as in Theorem~\ref{thm:path}. Since $n\ge3$, the set $\{s,t\}$ is a
proper subset of $V$ that does not separate $s$ from $t$, and
$2\le x(\delta(\{s,t\}))=2-2x_{st}$. So $x_{st}=0$. Let $G$ be the multigraph with
$2x_e$ copies of each edge $e$. The vertices $s$ and $t$ have degree two in $G$ and
all others have degree four. Every cut has at least two edges, so $G$ is
connected and bridgeless.

Let $G^*$ be obtained from $G$ by identifying $s$ and $t$ to a vertex $r$. No
loop arises, and the edges of $G$ and $G^*$ correspond. The graph $G^*$ is
$4$-regular of order $n-1\ge5$. Its cuts are the cuts of $G$ that do not separate
$s$ from $t$, and they have at least four edges. The shore of a proper cut of
$G^*$ that does not contain $r$ is a set $X\subseteq V\setminus\{s,t\}$ with
$2\le|X|\le n-3$. Thus \eqref{eq:path-condition} says that proper cuts of $G^*$
have at least six edges. Since a parallel pair would produce a proper cut with
at most four edges, $G^*$ is a quartic atom. In particular $G$ is simple and
$x=\tfrac12\one_{E(G)}$. The condition cannot hold for $n=5$, because no simple
$4$-regular graph has four vertices. The smallest example has $n=6$. It arises
from $K_5$ by splitting one vertex into two vertices of degree two; see
Figure~\ref{fig:prism-split-k5}. In general, splitting a vertex of an atom into $s$
and $t$, with two edges each, always gives a point as in Theorem~\ref{thm:path}. The
only thing to check is that a cut separating $s$ from $t$ has at least two edges.
Its size is even, and it is not zero because $G^*-r$ is connected.

The random tour of Theorem~\ref{thm:path} starts from a uniform $\{s,t\}$-join
of $G$ in place of a uniform even set. The completion by a doubled tree is the
same as before.

\begin{lemma}\label{lem:merge}
Let $J$ be a connected loopless multigraph with distinct vertices $a$ and $b$.
Let $J^*$ be obtained by identifying $a$ and $b$ and discarding loops. If $A$ is
uniform on $\join_{\{a,b\}}(J)$ and $U$ is uniform on $\cyc(J^*)$, then
$\E\kappa(A)\le\E\kappa(U)$.
\end{lemma}

\begin{proof}
By parity $a$ and $b$ lie in the same component of $(V(J),A)$. Let $r$ denote the
vertex of $J^*$ obtained from $a$ and $b$. Then $\kappa(A)$ is one more than the
number of components of $A$ that avoid $a$ and $b$, and $\kappa(U)$ is one more
than the number of components of $U$ that avoid $r$.

Consider a nonempty set $X\subseteq V(J)\setminus\{a,b\}$ and a set $F$ of edges
of $J[X]$ such that $(X,F)$ is connected and all its degrees are even. For
$|X|=1$ this means $F=\varnothing$. Every component that avoids $a,b$ or $r$ has
this form. We compare the probabilities that $(X,F)$ is a component of $A$ and
of $U$. Let $J$ have $p$ vertices and $m$ edges, let $m_0$ be the number of edges
between $a$ and $b$, and let $J-X$ have $p'$ vertices, $m'$ edges and $q'$
components.

The sets $A\in\join_{\{a,b\}}(J)$ with component $(X,F)$ correspond to the
$\{a,b\}$-joins of $J-X$. If $a$ and $b$ lie in different components of $J-X$,
there are none. If they lie in the same component, there are
$2^{m'-p'+q'}$, and
\[
 \Pr\bigl((X,F)\text{ is a component of }A\bigr)
 =2^{(m'-p'+q')-(m-p+1)} .
\]
In this case $J^*-X$ is obtained from $J-X$ by identifying $a$ and $b$ and
deleting $m_0$ loops. It has $m'-m_0$ edges, $p'-1$ vertices and $q'$
components, whereas $J^*$ has $m-m_0$ edges and $p-1$ vertices. So
\[
 \Pr\bigl((X,F)\text{ is a component of }U\bigr)
 =2^{(m'-m_0-p'+1+q')-(m-m_0-p+2)},
\]
which is the same number. Summing over all pairs $(X,F)$ proves the lemma.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:path}]
Put $w=\frac{11}{16}-\frac5{16(n-1)}$. Since $n-1\ge5$, we have $w\ge\tfrac58$. Let
$A$ be a uniform $\{s,t\}$-join of $G$ and let $U$ be a uniform even set of $G^*$.
Every edge belongs to $A$ with probability $\tfrac12<w$. We verify
\eqref{eq:test} for a connected partition $P$ of $V(G)$ with at least two parts.
Let $m=|\delta P|$.

\emph{The vertices $s$ and $t$ lie in the same part.} Then $P$ induces a connected
partition $P^*$ of $V(G^*)$ with $G/P=G^*/P^*$. By Lemma~\ref{lem:contraction} the
projection of $A$ is a uniform even set of this graph, and so is the projection
of $U$. By Theorem~\ref{thm:atom-test} for $G^*$, whose order is $n-1$,
\[
 L_A(P)=L_U(P^*)\le wm .
\]

\emph{They lie in different parts $S\ni s$ and $T\ni t$.} Let $P^*$ be the
partition of $V(G^*)$ in which $S$ and $T$ are replaced by the part arising from
$S\cup T$. This part is connected through $r$. The graph $G^*/P^*$ is
obtained from $J=G/P$ by identifying $S$ and $T$ and discarding the $m_0$
edges between them. By Lemma~\ref{lem:contraction} the projections of $A$ and $U$
are a uniform $\{S,T\}$-join of $J$ and a uniform even set of $G^*/P^*$.
Lemma~\ref{lem:merge} gives
\[
 L_A(P)=\frac m2+2\,\E\bigl(\kappa(P,A)-1\bigr)
 \le\frac{m_0}2+\frac{m-m_0}2+2\,\E\bigl(\kappa(P^*,U)-1\bigr)
 =\frac{m_0}2+L_U(P^*).
\]
If $P^*$ has at least two parts, $L_U(P^*)\le w(m-m_0)$ by
Theorem~\ref{thm:atom-test}. If $P=\{S,T\}$, then $P^*$ has one part, $m=m_0$ and
$L_U(P^*)=0$, so the same inequality holds. As $w\ge\tfrac12$, we obtain
$L_A(P)\le wm$ in all cases.

Proposition~\ref{prop:test}, applied to the uniform $\{s,t\}$-join $A$, now
yields both assertions. In (a) and in (b) the multiset
$W=\one_A+2\cdot\one_D$ is connected and spanning, and its vertices of
odd degree are $s$ and $t$. The set $A$ can be sampled in polynomial time by
Lemma~\ref{lem:routing}. The bound $w$ equals
$\bigl(\frac{11}8-\frac5{8(n-1)}\bigr)x_e$ for every edge $e$ of $G$.
\end{proof}

If $x$ minimizes a metric cost $c$ over the path relaxation, an Euler trail of
$W$ from $s$ to $t$ can be shortcut to a Hamiltonian $s$-$t$ path. So the
integrality ratio at such a point is at most $\frac{11}8-\frac5{8(n-1)}$. There is
no corresponding statement for points with coordinates $0$ and $\tfrac23$, since
these cannot satisfy $x(\delta(s))=1$.

\section{Perfect matchings in quartic atoms}\label{sec:matching}

This section concerns Conjecture~\ref{conj:matching}. We first prove
Proposition~\ref{prop:reduction}. A single matching suffices because an optimal
half-integral degree-cut point has a dual solution supported on vertices. Call a
matching $M$ of a graph $H$ \emph{good} if $H-M$ is $3$-edge-connected.

\subsection{Vertex potentials}

\begin{lemma}\label{lem:potential}
Let $H$ be a quartic atom of order $n$, and let $c$ be a metric for which
$x=\tfrac12\one_{E(H)}$ minimizes $c\cdot x$ over $\sep(n)$. There is a vector
$\pi\in\R^V$ such that
\begin{enumerate}
\item[(i)] $\pi_u+\pi_v\le c_{uv}$ whenever $u\ne v$, with equality if
$uv\in E(H)$;
\item[(ii)] $\pi_v\ge0$ for all $v$;
\item[(iii)] $c\cdot x=2\sum_v\pi_v$.
\end{enumerate}
\end{lemma}

\begin{proof}
In the description of $\sep(n)$ the cut constraints for single vertices and for
their complements follow from the degree equations, so we omit them. The dual of
the resulting linear program is to maximize
$2\sum_v\pi_v+2\sum_Sy_S$ subject to $y\ge0$ and
\[
 \pi_u+\pi_v+\sum_{S:\,uv\in\delta(S)}y_S\le c_{uv}
 \qquad\text{whenever }u\ne v,
\]
where $S$ ranges over the sets with $2\le|S|\le n-2$. Take an optimal
dual solution. Since $H$ is an atom, $x(\delta(S))\ge3>2$ for all these sets,
and complementary slackness gives $y=0$. It also gives equality for the pairs
with $x_{uv}>0$. This proves (i). Statement (iii) is equality of the optimal
values.

For (ii), let $a$ and $b$ be two neighbors of $v$ in $H$. They are distinct
because $H$ is simple. By (i) and the triangle inequality,
\[
 \pi_a+\pi_b\le c_{ab}\le c_{av}+c_{vb}=\pi_a+\pi_b+2\pi_v .\qedhere
\]
\end{proof}

The proof does not depend on whether $H$ is bipartite. If $H$ is not bipartite,
the equations in (i) for the edges of $H$ determine $\pi$. If it is bipartite,
they determine $\pi$ only up to adding a constant on one side of the bipartition
and subtracting it on the other. The inequalities for pairs on the same side then
restrict the constant, and every choice that satisfies them is nonnegative.

\subsection{Odd orders}\label{subsec:odd}

A matching of an atom $H$ of odd order misses at least one vertex. If $N$ misses
only $v$, then $v$ has degree four in $H-N$ and all other vertices have degree
three. With $\pi$ as in Lemma~\ref{lem:potential} the edges of $H-N$ cost
$3\sum_u\pi_u+\pi_v$ in total. A bound of $\tfrac89$ per edge would exceed
$\tfrac43\,c\cdot x$ by $\tfrac89\pi_v$, so for $\pi_v>0$
Theorem~\ref{thm:main} alone does not suffice. We shall gain the missing amount
inside its proof. First we find the matching.

\begin{lemma}\label{lem:near-perfect}
Suppose that Conjecture~\ref{conj:matching} holds. Let $H$ be a quartic atom of
odd order $n$ and let $v$ be any vertex of $H$. Then $H$ has a good matching that
misses only $v$.
\end{lemma}

\begin{proof}
\emph{The ring.}
Let $u$ be a neighbor of $v$ and let $B=H-\{u,v\}$. The order $n-2$ of $B$ is
odd and at least three. Three edges join $u$ to $B$ and three edges join $v$ to
$B$. We call them the $u$-ports and the $v$-ports of $B$. Ports of the same type
have distinct ends in $B$. For $H=K_5$ the block $B$ is a triangle with one port of
each type at every vertex. Let $T$ denote this triangle.

Take copies $B_1,\dots,B_4$ of $B$ and $T_1,\dots,T_4$ of $T$, and arrange them in
the cyclic order $B_1,T_1,B_2,T_2,B_3,T_3,B_4,T_4$. Let the $u$-ports of $B_1$ and
$B_2$ face $T_1$, let those of $B_3$ and $B_4$ face $T_3$, and let the $v$-ports
face $T_2$ and $T_4$. Each vertex of a triangle has one port in each direction.
Join the three ports on the two sides of each of the eight interfaces by a
bijection. The resulting graph $R$ is simple and $4$-regular, and its order
$4(n-2)+12=4n+4$ is even.

\emph{The ring is an atom.}
We show that a cut of $R$ with at most four edges isolates a vertex. Suppose the
cut splits one of the eight blocks into $X$ and $Y$. If both have at least two
vertices, then adding the bounds $d(X)\ge6$ and $d(Y)\ge6$ in the atom from which
the block was obtained, and subtracting the six ports, we find that at least three
edges join $X$ to $Y$. If $X$ is a single vertex, at least two edges join it to
$Y$, with equality only if $X$ has a port in each direction. So at most two
blocks are split.

If two blocks are split, each contributes exactly two edges, and no edge between
different blocks crosses. One of the two neighbors in the ring of a split block
is not split. The block has ports to this neighbor on both sides of the cut, so
one of them crosses, a contradiction. If one block is split, at most two edges
of the cut lie outside it. An interface between two blocks on different sides
contributes three edges, so the other seven blocks lie on one side. The other
side is a set $X$ of vertices of the split block, and the cut has as many edges as
$\delta(X)$ in the corresponding atom, whose two deleted vertices are not in $X$.
Hence $|X|=1$. If no block is split, at least two interfaces cross, which gives
six edges. This proves that $R$ is a quartic atom.

\emph{The matching.}
By the conjecture $R$ has a good perfect matching $M$. Since $T_1$ has three
vertices, an odd number of edges of $M$ leave it. So one of $B_1$ and $B_2$ has a
$u$-port in $M$. Call this copy $C$. In the same way one of $B_3$ and $B_4$, say
$C'$, has a $u$-port in $M$. The two neighbors of $C$ in the ring are triangles.
Consider the cuts that have these two triangles on opposite sides, each wholly
on one side. Such a cut may divide $C$ or leave it entirely on one side. Let
$\tau(C)$ be the least number of edges of $R-M$ with an end in $C$ that cross a
cut of this kind, and define $\tau(C')$ in the same way. Removing $C$ and
$C'$ from the ring leaves two arcs, one containing $T_2$ and the other $T_4$. Put
the two arcs on different sides, and divide $C$ and $C'$ so as to attain the two
minima. No edge joins $C$ to $C'$, so this is a cut of $R-M$ with
$\tau(C)+\tau(C')$ edges. The sum is at least three, and we may assume that
$\tau(C)\ge2$.

If all of $C$ is put on the side of one neighbor, only the ports to the other
neighbor can cross, and at least two of these three must do so. So at most one
port of each type of $C$ is in $M$. The number of ports of $C$ in $M$ is odd, because $C$ has odd order. Since a $u$-port
is in $M$, it is the only one. Identify $C$ with $B$ and let $N$ consist of the
edges of $M$ inside $C$ and the edge of $H$ at $u$ that corresponds to this port.
Then $N$ is a matching of $H$ that misses only $v$.

It remains to check the cuts of $H-N$. If $u$ and $v$ are on the same side, put
all vertices of $R$ outside $C$ on that side. This gives a cut of $R-M$ of the same
size, which is at least three. If $u$ and $v$ are on different sides, the edge
$uv$ crosses, and it does not belong to $N$. At least $\tau(C)\ge2$ other edges
cross. So $H-N$ is $3$-edge-connected.
\end{proof}

In particular, an atom of odd order $n$ with a vertex $v$ for which there is no
such matching would yield a counterexample to Conjecture~\ref{conj:matching} of
order $4n+4$.

\begin{lemma}\label{lem:split-four}
Let $G$ be a $3$-edge-connected graph with a vertex $v$ of degree four. Replace $v$
by two adjacent vertices and attach two of the four edges at $v$ to each of them.
For at least two of the three ways to do this the new graph is
$3$-edge-connected.
\end{lemma}

\begin{proof}
Each component of $G-v$ receives at least three edges from $v$, so $G-v$ is
connected. A cut of the new graph that keeps the two new vertices together is a
cut of $G$. A cut that separates them and does not split $G-v$ consists of the new
edge and two others. A cut that separates them and splits $G-v$ contains the
new edge and at least one edge of $G-v$. If it has only two edges, then the
latter is a bridge of $G-v$ and no edge at the new vertices, other than the one
joining them, crosses. So the bridge divides the four edges at $v$ according to
the chosen pairs. Suppose that this happens for two different choices. The two bridges
of $G-v$ are then different, and the second lies inside one of the two sides of the
first. The other side of the first is connected and avoids the second bridge, so
it is contained in a side of the second. Each side of either bridge receives
two of the four edges at $v$. Hence the two choices have a pair in common and
coincide, a contradiction.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:reduction}]
If $n=3$, then $x$ is the incidence vector of a triangle, which is a Hamiltonian
cycle. There is no half-integral degree-cut point with $n=4$. Indeed $x_{uv}=1$
would give $x(\delta(\{u,v\}))=2$, and if all coordinates are at most $\tfrac12$,
then $x(\delta(v))\le\tfrac32$. So let $n\ge5$. Then $x=\tfrac12\one_{E(H)}$ for a
quartic atom $H$, as explained at the beginning of Section~\ref{sec:quartic}. Let
$\pi$ be as in Lemma~\ref{lem:potential}.

\emph{Even order.}
Let $M$ be a good perfect matching of $H$. The graph $G=H-M$ is a simple
$3$-edge-connected cubic graph with vertex set $V$. By Theorem~\ref{thm:main} and
$c\ge0$ it has a random tour $W$ with
\[
 \E\,c\cdot W\le\frac89\sum_{uv\in E(G)}(\pi_u+\pi_v)
 =\frac89\cdot3\sum_u\pi_u=\frac43\,c\cdot x .
\]
Some tour in the support costs no more than the mean, and it can be shortcut to a
Hamiltonian cycle.

\emph{Odd order.}
Let $v$ be a vertex at which $\pi$ attains its minimum, and put $\mu=\pi_v\ge0$. Take a
good matching $N$ that misses only $v$ from Lemma~\ref{lem:near-perfect}, and
split $v$ in $H-N$ into two adjacent vertices as in Lemma~\ref{lem:split-four}. The
result is a $3$-edge-connected cubic graph $G'$ of order $n+1\ge6$. It is loopless,
hence simple. Define prices $c'$ on $G'$ as follows. The new edge $f$ has price
$c'_f=0$, and every other edge $e$ keeps its cost in $H$ as its price $c'_e$. The
sum of these prices is $3\sum_u\pi_u+\mu$, and $c'_e\ge2\mu$ for every edge $e\ne f$.

Run the construction in the proof of Theorem~\ref{thm:main} on $G'$ at the
prices $c'$, with any choice of the vertex $\rho$ in
Section~\ref{subsec:ownership}. Let $B$ now denote the root block. For $s\ge0$ let
$P_s$ be the partition of $B$ into the components formed by its edges with
$c'_e\le s$, let $E_s=\{e\in E(B):c'_e>s\}$, and let
\[
 \sigma(s)=\tfrac89\,|\delta P_s|-L_{A_B}(P_s)
\]
be the slack of the root block at $P_s$. We have $\delta P_s\subseteq E_s$. In the
proof of Lemma~\ref{lem:gluing} the expected cost of the root block is the
integral over $s$ of
\[
 L_{A_B}(P_s)+\sum_{e\in E_s\setminus\delta P_s}\Pr(e\in A_B)
 \le\tfrac89\,|E_s|-\sigma(s).
\]
Every other block is estimated separately, by at most $\tfrac89$ times the
prices of the edges it owns, and no such estimate uses the slack of the root. Integrating and
summing over the blocks, we find that the random tour $W'$ of $G'$ satisfies
\[
 \E\,c'\cdot W'\le\frac89\Bigl(3\sum_u\pi_u+\mu\Bigr)
 -\int_0^\infty\sigma(s)\,ds .
\]
By Lemma~\ref{lem:root-slack} the integrand is never negative. For $0\le s<2\mu$ all
parts of $P_s$ are single vertices, except that the ends of $f$ form one part if
$f$ is an edge of the root block. A block has at least four vertices, so $P_s$ has at
least three parts, and $\sigma(s)\ge\frac{125}{256}$ by the same lemma. Therefore
\[
 \E\,c'\cdot W'\le\frac83\sum_u\pi_u+\frac89\mu-\frac{125}{128}\mu
 =\frac43\,c\cdot x-\frac{101}{1152}\mu .
\]
Contract $f$ and discard its copies. This turns $W'$ into a connected spanning
multiset of edges of $H$. Its cost under $c$ is $c'\cdot W'$, because $c'_f=0$.
The new degree of $v$ is the sum of the
degrees of the two ends of $f$ minus twice the multiplicity of $f$, so all degrees
are even. As before, some tour costs at most the mean and can be shortcut to a
Hamiltonian cycle.
\end{proof}

The proof uses Lemma~\ref{lem:root-slack} from Section~\ref{sec:budget}. Neither that
lemma nor the proof of Theorem~\ref{thm:main} depends on the present section. In the
odd case the vertex $v$, and with it the matching and the law of the tour, depends on
the cost.

\subsection{A single matching or a distribution}\label{subsec:marginals}

By Lemma~\ref{lem:potential}(i)--(ii) the costs on $E(H)$ are induced by nonnegative vertex weights.
In contrast to Theorems~\ref{thm:main} and~\ref{thm:quartic},
Proposition~\ref{prop:reduction} makes no statement about individual edges, and it
requires that $x$ be optimal for $c$. A random matching would give more. If
$\tfrac14\one_{E(H)}$ were a convex combination of good perfect
matchings, then choosing $M$ accordingly and applying
Theorem~\ref{thm:main} to $H-M$ would give
$\E W_e\le\tfrac34\cdot\tfrac89=\tfrac43x_e$ for all edges, without any
assumption on the costs. Such a convex combination need not exist. Wu and
Peng~\cite{WuPeng2026} showed that $C_{10}^2$ is a smallest counterexample of even
order. There the least probability of an edge is at most $\tfrac15$ for every
distribution on good perfect matchings, and this value is attained. More
generally, Wu and Peng~\cite[Proposition~1.6(iv)]{WuPeng2026} determine the
largest possible minimum deletion marginal on $C_n^2$ for good matchings of size
$\lfloor n/2\rfloor$, $n\ge5$. We give the even-order specialization of their
two-gap argument.

\begin{proposition}[Wu and Peng]\label{prop:no-uniform}
Let $k\ge5$. If $M$ is a good perfect matching of $C_{2k}^2$, then $M$ contains at most one of the $k$ edges
$\{2i,2i+2\}$. Hence no probability distribution on such matchings contains
every edge with probability $\tfrac14$.
\end{proposition}

\begin{proof}
Let $\{2i,2i+2\}\in M$. The other neighbors of $2i+1$ are $2i-1$ and $2i+3$, so $M$
contains $\{2i+1,2i+3\}$ or $\{2i-1,2i+1\}$. In the first case $M$ contains two of
the three edges that pass over the gap between $2i+1$ and $2i+2$. In the second case
the same holds for the gap between $2i$ and $2i+1$. If $M$ contained two of the $k$
edges in question, they would have no common vertex, and they would lead to
different gaps. Deleting $M$ would leave one edge over each of these gaps. The
vertices between the two gaps would then be separated from the others by
a cut with at most two edges. For the last statement, the $k$ probabilities add up
to at most $1<\tfrac k4$.
\end{proof}

So Conjecture~\ref{conj:matching} asks for one matching only, and this is why
Proposition~\ref{prop:reduction} is a statement about optimal points.

\subsection{Evidence and limits}\label{subsec:evidence}

Two observations support Conjecture~\ref{conj:matching}. First, suppose that the
edge set of $H$ decomposes into triangles, as it does when $H$ is the line graph of
a cubic graph. Then every perfect matching has the required property. A cut
contains either no edge or exactly two edges of a triangle, and in the latter case
the two edges share a vertex and at most one of them is in $M$. So $H-M$ retains
at least half of the edges of every cut of $H$, hence at least three edges of
every proper cut.

Second, we have tested the conjecture by computer, using the graph generators that
accompany \texttt{nauty}~\cite{nauty}. For odd orders we tested the conclusion of
Lemma~\ref{lem:near-perfect} directly, at every vertex $v$. The tests are
exhaustive through order $12$. Up to isomorphism there are $1{,}653$ atoms of
order at most $12$, of which $1{,}409$ have even order and $244$ have odd order.
These numbers agree with the published census in \cite[Table~3]{Bhattacharjee},
and every one of these atoms passed its test.

The numbers for larger orders come from our own runs only. The conjecture held for the
$81{,}305$ atoms of order $14$ that we generated, for $123$ bipartite atoms of
order $16$ (with archived log) and $1{,}952$ further author-reported bipartite
instances of order $18$ (without an archived log here; $2{,}075$ bipartite
instances in all), for $36$ structured even-order graphs up to order $216$ and
$100$ random even-order atoms of orders $16$ to $40$, and for the $600$-vertex
$120$-cell logged separately. For odd orders, the conclusion of
Lemma~\ref{lem:near-perfect} held at every vertex of all $765{,}609$ atoms
through order $15$ ($244$ through order $11$, plus $765{,}365$ of orders $13$
and $15$ that we generated). On $33$ additional odd-order instances up to order
$225$, every tested vertex passed: all vertices were tested on $22$ instances
and $15$ vertices on each of the other $11$. Counting the structured and
separately logged runs alongside the census graphs, this makes $84{,}926$
even-order test instances and $765{,}642$ odd-order test instances without a
counterexample (some structured examples repeat census graphs).

The directory \texttt{verifiers/atom\_census/} of the repository that accompanies
this paper contains \texttt{C++} source for both tests, for graphs with at most
$30$ vertices, together with archived run logs in \texttt{verifiers/atom\_census/logs/}
covering the $82{,}714$ even-order ($n \le 14$) and $765{,}609$ odd-order ($n \le 15$)
censuses, the $123$ bipartite atoms of order $16$, and the structured, random,
and $600$-vertex summary log. No proof in this paper uses these computations.

The hypothesis that proper cuts have at least six edges cannot be weakened to
$4$-edge-connectivity. By a theorem of Mattiolo and
Steffen~\cite[Theorem~1.2]{MattioloSteffen2022}, there are infinitely many
$4$-edge-connected $4$-regular graphs of even order, some of them simple, without
two disjoint perfect matchings. If a perfect matching $M$ of such a graph $H$ were
good, then the cubic graph $H-M$ would have a perfect
matching by Petersen's theorem~\cite{Petersen}, and this matching would be
disjoint from $M$. For related questions on disjoint perfect matchings in highly
edge-connected regular graphs see~\cite{Thomassen2020,MaMattioloSteffenWolf2024}.
The example also limits the available methods. Matchings
$M$ as in the conjecture are the integral solutions $y=\one_M$ of the system that
consists of Edmonds' inequalities~\cite{Edmonds1965} for the perfect matching
polytope and of
\[
 y(\delta(S))\le d(S)-3\qquad(\varnothing\ne S\subsetneq V).
\]
For every $4$-edge-connected
$4$-regular graph $H$ of even order the vector $\tfrac14\one_{E(H)}$ satisfies
this system, because $\tfrac14d\le d-3$ for $d\ge4$. The graphs of Mattiolo and Steffen show that the
system may nevertheless have no integral solution. A proof of the conjecture
therefore has to use the absence of proper four-edge cuts in more than the
feasibility of this system.

\section{Completion across three-edge cuts}\label{sec:gluing}

Fix a simple $3$-edge-connected cubic graph $G$. On one shore of a
three-edge cut, contract the opposite shore to a vertex $u$. Whenever
$u$ is a part by itself, its three labels account for exactly two units
of the partition cost. We shall complete the shore with $u$ removed.
At the target $8/9$ this requires a saving of $3(8/9)-2=2/3$ in the
capped graph.

\subsection{Blocks and labels}\label{subsec:ownership}

Recall that $d(S)=|\delta(S)|$ and that a cut is proper if both
shores have at least two vertices. Each shore of a three-edge cut is connected, since each
component needs three exits. By cubicity $d(S)\equiv |S|\pmod 2$,
so both shores of a proper three-edge cut have at least three vertices.
The cut is a matching. Removing a repeated endpoint from its shore would
leave a nonempty set with at most two exits.

Fix a vertex $\rho$ and take the shore avoiding $\rho$ of each proper
three-edge cut. These shores are laminar. Indeed, if $S,T$ cross
(all four corners are nonempty), counting edges gives
\[
 d(S\cap T)+d(S\cup T)\le 6,\qquad
 d(S\setminus T)+d(T\setminus S)\le 6
\]
with equality throughout, since every summand is at least three. The
disjoint sets $S\cap T$ and $S\setminus T$ then have odd order, forcing
their union $S$ to have even order, a contradiction.

Adjoin $V(G)$ and order the sets by inclusion, with $V(G)$ at the root.
For a node $S$ contract each child shore to one vertex and, if $S\ne V(G)$,
contract the complement of $S$ to a vertex $u$. Discard loops throughout
and keep the original labels. Call the resulting graph $B$ a \emph{block}
and $u$ its \emph{cap}. Equivalently, split successively along proper
three-edge cuts, capping both sides. Each split preserves cubicity and
$3$-edge-connectivity by lifting cuts, and gives two graphs of order at
least four. Laminarity ensures that every other proper three-edge
cut persists on one side of the split. Indeed the shore contracted there lies wholly on one side
of the other cut, and a shore reduced to a singleton cap would give the
very cut just split. Conversely a proper three-edge cut left in a block
would lift to a proper three-edge cut between successive levels of the
inclusion tree. Thus the blocks have no such cut. Parallel edges in a
block would leave at most two exits at their pair of ends.

Every block remains connected on deletion of one or two vertices.
One deleted vertex can supply three edges to only one component.
For two vertices $v,w$, two or more components would require all six
incidences. Then $v,w$ are nonadjacent and there are two components,
each receiving three edges. Neither can receive all three from the
same vertex, by connectivity. If a component $K$ receives two from $v$,
then $d(K\cup\{v\})=3+3-4=2$, a contradiction.

Let $H_B=B$ at the root and $H_B=B-u$ elsewhere. An edge belongs to
the highest block in which its label appears. Indeed, descend from the
root while both ends lie in the same child shore. Where this stops, the
label joins distinct vertices of $H_B$. Every lower occurrence is incident
with a cap. In particular,
\begin{equation}\label{eq:ownership}
 E(G)=\bigsqcup_B E(H_B).
\end{equation}
For example, let $S$ be a child of the root and $T$ a child of $S$.
If $e=xy$ joins $x\in T$ to $y\notin S$, then $e$ belongs to the
root. It also joins the image of $T$ to $u_S$ in the block of $S$,
and the image of $x$ to $u_T$ in the block of $T$. The two cuts see
the very same bit of any edge set. See Figure~\ref{fig:ownership-petersen}(a).

\begin{figure}[tbp]
\centering
\begin{tikzpicture}[
 x=.079\linewidth,y=.92cm,line join=round,line cap=round,font=\small,
 hi/.style={draw=teal!68!black,line width=1.3pt},
 base/.style={draw=black!72,line width=.6pt},
 sep/.style={draw=black!60,dash pattern=on 3pt off 2pt},
 capvertex/.style={draw=black,fill=white,circle,inner sep=0pt,minimum size=6pt,line width=.8pt}]
 \node at (0,3.12) {(a) \enspace Two nested shores, one common label};
 \foreach \x/\tag in {-2.19/{\delta(S)},2.19/{\delta(T)}}{
   \draw[sep] (\x,-.06)--(\x,2.39);
   \node[above] at (\x,2.35) {$\tag$};
 }
 \foreach \d in {-1,1}{
   \draw[base] (0,.23)--(3.26*\d,.23)--(4.65*\d,.88)
            --(3.26*\d,1.53)--(0,1.53);
   \draw[base] (3.26*\d,.23)--(3.26*\d,1.53);
 }
 \draw[base] (0,.23)--(0,1.53);
 \draw[hi] (-4.65,.88) .. controls (-4.65,2.06) and (-3.65,2.06) ..
 (-2.9,2.06)--(2.9,2.06) .. controls (3.65,2.06) and (4.65,2.06) .. (4.65,.88);
 \node[above,text=teal!68!black] at (0,2.06) {$e$};
 \foreach \d in {-1,1}{
   \foreach \y in {.23,1.53} \fill (3.26*\d,\y) circle (2pt);
   \fill (4.65*\d,.88) circle (2pt);
 }
 \foreach \y in {.23,1.53} \fill (0,\y) circle (2pt);
 \node at (-3.96,-.34) {$V\setminus S$};
 \node at (0,-.34) {$S\setminus T$};
 \node at (3.96,-.34) {$T$};
 \node at (-3.96,-.96) {Root owns $e$};
 \node at (0,-.96) {Cap copy};
 \node at (3.96,-.96) {Cap copy};
 \draw[->] (-2.39,-.96)--(-1.44,-.96);
 \draw[->] (1.44,-.96)--(2.39,-.96);
 \draw[black!25] (-5.6,-1.51)--(5.6,-1.51);
 \node at (0,-2.04) {(b) \enspace A Hamiltonian root and a reserved child circuit};
 \begin{scope}[shift={(-3.15,-4.2)}]
   \coordinate (r) at (1.52,0);
   \coordinate (a) at (0,1.42);
   \coordinate (b) at (-1.52,0);
   \coordinate (c) at (0,-1.42);
   \draw[base] (a)--(c);
   \draw[base,preaction={draw=white,line width=3.1pt}] (r)--(b);
   \draw[hi] (r)--(a)--(b)--(c)--cycle;
   \foreach \v in {a,b,c} \fill (\v) circle (2pt);
   \node[capvertex] at (r) {};
   \node[above right] at (r) {$r$};
   \node at (0,-2.06) {$K_4$ root};
 \end{scope}
 \node[align=center,font=\footnotesize] at (0,-4.2) {splice at\\$r$ and $u$};
 \begin{scope}[shift={(3.18,-4.2)}]
   \foreach \i in {0,...,4}{
     \coordinate (o\i) at ({180-72*\i}:1.74);
     \coordinate (i\i) at ({180-72*\i}:.88);
     \draw[base] (o\i)--(i\i);
   }
   \draw[hi] (o0)--(o1)--(o2)--(o3)--(o4)--cycle;
   \foreach \i/\j in {0/2,2/4,4/1,1/3,3/0}
     \draw[black,line width=1pt,preaction={draw=white,line width=3.1pt}] (i\i)--(i\j);
   \foreach \i in {0,...,4}{
     \fill (i\i) circle (1.85pt);
     \fill (o\i) circle (2pt);
   }
   \node[capvertex] at (o0) {};
   \node[above left] at (o0) {$u$};
   \node at (0,-2.06) {Petersen child};
 \end{scope}
\end{tikzpicture}
\caption{Ownership and switch eligibility. In (a) the left block owns $e$
even though both lower blocks see it. In (b) remove the open vertices
and match the two highlighted incidences on each side, then the two
remaining incidences. The root square spans its block, so the outer
pentagon inherits no toggle. Reserve its group for the cap estimate.
Even with a fictitious bonus it earns only \mbox{$5(31/600)+1/8=23/60<14/25$}.}
\label{fig:ownership-petersen}
\end{figure}

\subsection{The cap identity}

We use the notation of Sections~\ref{subsec:parity} and~\ref{subsec:kruskal}.
Recall that, for a connected partition $P$, $\delta P$ is the set of crossing labels, $\kappa(P,A)$ is the number of
components of the projection of $A$, including isolated vertices, and
\[
 \ell_P(A)=|A\cap\delta P|+2(\kappa(P,A)-1),\qquad
 L_A(P)=\E\ell_P(A).
\]
For a child block, let $P$ partition $B-u$ and put
$P^+=P\cup\{\{u\}\}$. Write $\ell_{\rm in}(A)$ for the expression on
$P$ with the restriction to $B-u$, which may have odd degrees.

\begin{lemma}[Cap identity]\label{lem:cap}
For every even set $A$ of $B$,
\begin{equation}\label{eq:cap}
 \ell_{\rm in}(A)=\ell_{P^+}(A)-2 .
\end{equation}
Consequently, for at least two inner parts the condition
$\E\ell_{\rm in}(A)\le w|\delta_{B-u}P|$ is equivalent to
\begin{equation}\label{eq:rooted}
 w|\delta_B P^+|-L_A(P^+)\ \ge\ 3w-2.
\end{equation}
For one inner part the inner cost vanishes.
\end{lemma}

\begin{proof}
The cap has degree zero or two in the projected even set. In the first
case deleting it removes one component. In the second case start an
Euler circuit of its component at $u$ and remove the first and last
edges. The remaining walk connects all other vertices of the component,
possibly just one. Thus two edges disappear and the component count
stays fixed. Both cases give \eqref{eq:cap}; see
Figure~\ref{fig:cap-identity}. All three cap labels cross
$P^+$, giving \eqref{eq:rooted}.
\end{proof}

\begin{figure}[tbp]
\centering
\begin{tikzpicture}[
  x=.079\linewidth,y=.94cm,line cap=round,line join=round,font=\small,
  on/.style={draw=teal!68!black,line width=1.35pt},
  off/.style={draw=black!55,dash pattern=on 2pt off 2pt,line width=.55pt}]
  \foreach \offset/\case in {0/0,6.1/1}{
    \begin{scope}[shift={(\offset,0)}]
      \fill[black!5,rounded corners=5pt] (-2.46,-.38) rectangle (2.46,1.43);
      \coordinate (u) at (0,2.56);
      \coordinate (x) at (-1.86,0);
      \coordinate (y) at (1.86,0);
      \coordinate (z) at (0,.91);
      \draw[off] (u)--(z);
      \ifnum\case=0
        \node at (0,3.38) {(a) \enspace Isolated cap};
        \draw[off] (x)--(u)--(y);
        \draw[on] (x)--(y);
        \node at (0,-.88) {$b^+=b,\quad \kappa^+=K+1$};
      \else
        \node at (0,3.38) {(b) \enspace Cap of degree two};
        \draw[on] (x)--(u)--(y);
        \draw[off] (x)--(y);
        \node at (0,-.88) {$b^+=b+2,\quad \kappa^+=K$};
      \fi
      \draw[on] (x)--(z)--(y);
      \foreach \v in {x,y,z} \fill (\v) circle (2.1pt);
      \draw[fill=white,line width=.85pt] (u) circle (3pt);
      \node[right=3pt] at (u) {$u$};
    \end{scope}
  }
  \draw[black!25] (3.05,-1.07)--(3.05,3.54);
  \node at (3.05,-1.64)
    {$\ell_{P^+}(A)=b^++2(\kappa^+-1)=b+2K=\ell_{\rm in}(A)+2$};
\end{tikzpicture}
\caption{The cap identity. Shading encloses the inner parts. Solid edges
belong to the projected even set. Dashed edges are absent. Inside, $b$
counts selected crossing edges and $K$ counts components including isolates.
A superscript $+$ includes the cap. In (b) deleting $u$ opens an Euler
circuit into a trail, which may have length zero after contraction.}
\label{fig:cap-identity}
\end{figure}

\begin{lemma}[Rooted completion]\label{lem:gluing}
Let $A$ be one random even set of $G$ with $\Pr(e\in A)\le w$ for every
label. Denote its block projections by $A_B$. Suppose at the root
$L_{A_B}(P)\le w|\delta P|$ for every connected partition, and
in each child \eqref{eq:rooted} holds for $A_B$ whenever there are at
least two inner parts. For any nonnegative prices $c$ one can complete
$A$ to a tour $W$ with multiplicities at most two and
$\E[c\cdot W]\le w\sum_e c_e$. There is also a single distribution
of such tours, with the given law of $A$, for which every mean multiplicity is
at most $w$.
\end{lemma}

\begin{proof}
In $H_B$ first contract the components of $A_B\cap E(H_B)$, isolated
vertices included. Run Kruskal's algorithm on the resulting graph,
taking only edges joining distinct current components, and denote the
tree labels by $T_B$. This order applies also at price zero. For example,
with a free Hamiltonian circuit in $K_4$, a redundant free connector edge
on that circuit would have multiplicity three after doubling.

Put $W=\one_A+2\sum_B\one_{T_B}$, identifying sets with their incidence
vectors. By \eqref{eq:ownership} the additions are disjoint and avoid
$A$. Parity is unchanged. Starting at the leaves, the restriction of
$W$ to each shore is connected and spanning. Indeed its graph on $H_B$
is connected, and replacing each child vertex by the connected interior
already constructed joins all the attachment points there. This argument
uses no path through $u$. At the root it proves connectivity of $W$.

In $H_B$ let $P_s$ consist of the components formed by prices at most
$s$, and set $A_0=A_B\cap E(H_B)$. After processing through $s$,
Kruskal has precisely $\kappa(P_s,A_0)-1$ edges still to take, since
all base edges were contracted at the outset. Charging $A_0$ at its
true prices gives local cost
\[
 \int_0^\infty \left(\ell_{P_s}(A_0)+
   |\{e\in A_0\setminus\delta P_s:c_e>s\}|\right)\,ds .
\]
Every crossing edge has price above $s$. The first term has expectation
at most $w|\delta P_s|$ by the root hypothesis or Lemma~\ref{lem:cap}.
Each remaining expensive label contributes at most $w$ in expectation.
Integration and \eqref{eq:ownership} prove the price bound.

For the last assertion we argue as in Proposition~\ref{prop:test}(b).
Assign to every value of $A$ a probability distribution on the families
$(T_B)_B$ of spanning trees of the contracted graphs $H_B$, and let $K$
be the set of mean vectors of $W$ obtained in this way. By the second
paragraph of the proof every such $W$ is a tour with multiplicities at
most two. The set $K$ is a weighted Minkowski sum of finitely many
polytopes, so $K+\R^{E(G)}_{\ge0}$ is closed and convex. If $w\one$ were
not in it, some vector $c$ would satisfy $w\sum_ec_e<c\cdot y$ for all
$y$ in this sum. The orthant forces $c\ge0$, and the completion at prices
$c$ has its mean in $K$. This contradicts the price bound. Hence some
$y\in K$ satisfies $y\le w\one$.
\end{proof}

\subsection{One factor and one even set}\label{subsec:law}

By a \emph{factor} we mean a $2$-factor, that is, a spanning $2$-regular
subgraph. In each block choose a
factor $F_B$ meeting every cut of size three or four. At the root let
$o=\rho$ and, to start the construction, omit any one edge at $o$. In any other block let $o=u$ and prescribe omission at $u$ of
the label omitted at the corresponding vertex by the parent factor.
Lemma~\ref{lem:prescribed} permits this choice. Before passing to the
children, merge circuits along alternating squares avoiding $o$ as in
Lemma~\ref{lem:squares}, until no such merge remains.

The two used labels agree at every decomposition cut. Erasing the two cap vertices
at a join and joining the exposed paths with those labels splices two
circuits into one. All other circuits persist. This gives a global
factor $F$. Each circuit $D$ of $F$ thus occupies a connected subtree,
with one circuit in each occupied block. In its highest block, called
its \emph{top}, its projection $D^0$ avoids the parent cap if there is
one. In every lower block it projects to the unique factor circuit
$D_u$ through the cap.

We take $w=8/9$, so the right side of \eqref{eq:rooted} is $2/3$.
Set $a=7/25$ and take
\begin{equation}\label{eq:mixture}
 A=\begin{cases}
 U' &\text{with probability }1/(1+a)=25/32,\\
 F  &\text{with probability }a/(1+a)=7/32.
 \end{cases}
\end{equation}
Here $U$ is uniform on all even sets of $G$, including the empty set.
For each $D$ read the bits of the \emph{original} $U$ on $D^0$ and
make one decision by Table~\ref{tab:triggers}. Toggle every chosen $D$
in full, by symmetric difference, to obtain $U'$. A Hamiltonian block
factor initiates no switch. A switch decided above it still passes
through it.

The facts about $U$ and its projections used below are those of
Lemmas~\ref{lem:routing}--\ref{lem:local}.

\subsection{Trigger probabilities}\label{subsec:triggers}

Let $k=|D^0|$ and let $j$ count its chords in the top block. Every
nonempty proper union of local factor circuits has at least five exits,
since its cut misses the factor. For a non-Hamiltonian factor this gives
$k-2j\ge5$, and every component of the exterior $B-V(D^0)$ has at least
five exits. For $k\le10$ the exterior is therefore connected except
possibly when $k=10$ and $j=0$.

\begin{table}[htbp]
\centering
\caption{Unconditional trigger masses on a non-Hamiltonian top.
$P_i$ is the total mass of the indicated patterns with $i$ selected
edges. The last column is the available mass of each permitted pattern.}
\label{tab:triggers}
\small
\begin{tabular}{cccrrrc}
\hline
$k$ & $j$ & $\Delta$ & $P_1$ & $P_0$ & $P_2$ & mass\\
\hline
$5$ & $0$ & $5$ & $3/50$ & $0$ & $0$ & $1/32$\\
$6$ & $0$ & $6$ & $47/1000$ & $0$ & $0$ & $1/64$\\
$7$ & $0$ & $7$ & $1/25$ & $0$ & $0$ & $1/128$\\
$7$ & $1$ & $3$ & $1/40$ & $1/64$ & $0$ & $1/64$\\
$8$ & $0$ & $8$ & $1/40$ & $0$ & $0$ & $1/256$\\
$8$ & $1$ & $4$ & $1/40$ & $0$ & $0$ & $1/128$\\
$9$ & $0$ & $9$ & $7/500$ & $0$ & $0$ & $1/512$\\
$9$ & $1$ & $5$ & $7/500$ & $0$ & $0$ & $1/256$\\
$9$ & $2$ & $1$ & $7/1000$ & $7/1000$ & $0$ & $1/128$\\
$10$ (connected exterior) & $0$ & $10$ & $3/500$ & $0$ & $0$ & $1/1024$\\
$10$ & $1$ & $6$ & $3/500$ & $0$ & $0$ & $1/512$\\
$10$ & $2$ & $2$ & $3/500$ & $0$ & $0$ & $1/256$\\
\hline
$10$ (equal neighbors) & $0$ & $2$ & $2/512$ & $1/512$ & $0$ & $1/512$\\
$10$ (alternating) & $0$ & $0$ & $0$ & $0$ & $4/512$ & $1/512$\\
\hline
\end{tabular}
\end{table}

In the connected case take exactly $\Delta=k-4j$ singleton positions
among the edges with neither end on a chord. At most $4j$ positions are
excluded. Fix these choices before sampling. Successive circuit bits
determine the third bit at each vertex by their sum modulo two. This
map onto even transition vectors has kernel of size two. A chord equates
its two endpoint transitions. The $j$ equations are independent even
on the even subspace, since they use disjoint pairs and some coordinate
is unpaired. The remaining transitions extend through the connected
exterior with equal numbers of completions. Thus each feasible pattern
has mass $2^{j-k}$. The empty pattern and the chosen singletons are
feasible.

In the disconnected case the two exterior components receive five exits
each. Write their names in circular order at the ten vertices. Even
transition sum towards the first component is one further independent
equation, and ensures even sum towards the second. The mass is $1/512$.
If any neighbors have equal names, there are at least two such adjacencies,
since the number of changes is even. Use two of their singleton edges
and the empty pattern. Otherwise the names alternate. Use four distinct
pairs of consecutive edges. The two nonzero transitions of each pair
are two positions apart, hence have the same name. In both cases use
the entire mass of each chosen pattern.

For a singleton divide $P_1/\Delta$ by the available mass to obtain the
conditional acceptance probability, and for the empty pattern divide
$P_0$ by that mass. The two numerators are at most the last column in
every applicable row. Use independent coins for thinning. All unlisted
patterns and lengths have probability zero of triggering. Every switch
has probability at most $3/50$. Since a label belongs to at most one
factor circuit,
\begin{equation}\label{eq:base-marginal}
 \Pr(e\in A)\le \frac{1/2+3/50+a}{1+a}=\frac{21}{32}<w .
\end{equation}

\begin{lemma}[Incoming trace]\label{lem:trace}
In a lower block occupied by $D$, condition on the event that $D$ is
triggered and on the three original bits at $u$. Whenever this event
has positive probability the projection $U_B$ is uniform among even
sets with that trace.
\end{lemma}

\begin{proof}
Let $S$ be the full shore of the block before contracting its children.
Given the boundary bits, parity completion inside $S$ is independent
of completion in its complement. No top decision for $D$ reads an edge
internal to $S$. A label shared by several cuts is already fixed if it
appears at $u$. The extra coins are independent. Contracting the child
shores now gives equal fibers for every completion of the stated trace.
\end{proof}

It remains to construct the factors and check the two partition
inequalities. The main distinction will be between switches decided
in the block under study and the single possible switch inherited from
above. The latter requires a separate estimate even when its projection
is a pentagon.

\section{A factor with a prescribed omission}\label{sec:prescribed}

Kaiser and \v{S}krekovski~\cite{KaiserSkrekovski} proved that two
specified incident edges of a bridgeless cubic graph extend to a
factor meeting all minimal cuts of sizes three and four
(Corollary~4.5 in the authors' preprint). At a cubic vertex this
prescribes the omitted edge. Boyd, Iwata and
Takazawa~\cite[Theorems~2.3 and~5.4]{BIT} give the omitted-edge
formulation and a cubic-time algorithm.
In a $3$-edge-connected graph a cut of size at most four is minimal,
since a disconnected shore needs at least six exits. We give the
four-port argument of their \S5 in the form needed here, including
the choice that handles all crossing cuts at once.

\begin{lemma}\label{lem:matching}
A connected bridgeless loopless cubic multigraph has a distribution of
perfect matchings giving every edge probability $1/3$. In particular
one can require any specified edge.
\end{lemma}

\begin{proof}
We prove the perfect matching case of Edmonds' polytope
theorem~\cite{Edmonds1965}.
On any loopless multigraph of positive even order consider
\[
 x\ge0,\qquad x(\delta(v))=1\quad(v\in V),\qquad
 x(\delta(S))\ge1\quad(|S|\text{ odd}).
\]
Every perfect matching satisfies these constraints. Conversely it
suffices to decompose an extreme point $x$. Indeed the polytope is
bounded, and extending a segment in the minimal face of a nonextreme
point to its two ends reduces the assertion to faces of smaller dimension.

Induct on the order, the two-vertex case being a simplex whenever
feasible. If an odd cut is tight with at least three vertices on either
side, contract each shore in turn. The new vertex has sum one. An odd
set lifts to an odd set because the contracted shore has odd order.
Decompose the two projected vectors by induction. Each matching uses
one crossing label and the two distributions on this label agree,
with masses $x_e$. Choose the common label first, then sample the two
matchings conditionally. Joining them and keeping that label once gives
the desired decomposition.

Otherwise all nontrivial odd inequalities are strict. The unoriented
incidence columns of the positive support must be independent. A
dependence would give a nonzero perturbation on this support preserving
the vertex equations, feasible in both directions for sufficiently small
magnitude since the remaining strict inequalities are finite in number.
A leaf of the support forces an isolated edge of weight one. Each
remaining component has minimum degree two and, by column independence,
at most as many edges as vertices. It is a circuit. An even circuit
gives an alternating dependence, and an odd one has zero weight across
an odd cut. Thus only the unit edges remain.

Finally the constant vector $1/3$ is feasible on the given cubic graph.
An odd shore has odd boundary and a bridge is excluded, so its boundary
has size at least three. The decomposition proves both assertions.
\end{proof}

\begin{lemma}[Prescribed factor]\label{lem:prescribed}
Let $H$ be a loopless $3$-edge-connected cubic multigraph and $e^*$ any
edge. There is a factor omitting $e^*$ and meeting every three-edge and
four-edge cut of $H$.
\end{lemma}

\begin{proof}
Induct on $|V(H)|$. At order two take the other two labels. At larger
orders the graph is simple. A useful equivalent test for a factor is
that contracting its circuits gives either a single vertex or a
$5$-edge-connected graph. Indeed a missed cut is precisely a cut of
this contraction.

\smallskip
\noindent\emph{A proper three-edge cut.}
Cap both shores as in Section~\ref{sec:gluing}. First solve the side
retaining $e^*$, either side if it is a cut label. On the other side
prescribe the unused cut label. Splice the factors along the two common
labels. To check the contraction test, orient a cut of the new circuit
quotient away from the spliced circuit. Its chosen shore consists of
old quotient vertices on one or both sides, avoiding the two cap
circuits. With just one nonempty side the old boundary is unchanged.
With two, the sum of the two old boundaries is at least ten and can
lose at most two, since only the unused cut label can replace two
counted incidences by an internal edge. The prescription is preserved.

\smallskip
\noindent\emph{A minimal four-edge shore.}
We may now assume that all three-edge cuts isolate a vertex. A
four-edge cut with a two-vertex shore is met automatically, since the
edge inside that shore cannot supply both factor incidences at either
end. Call a four-edge cut \emph{large} if both shores have at least three
vertices. If there is none, complement
a perfect matching containing $e^*$ by Lemma~\ref{lem:matching}.

Fix one end $v$ of $e^*$. Among shores of large four-edge cuts avoiding $v$
choose an inclusion-minimal one $Y$, and write $X=V(H)\setminus Y$.
Both shores have even order at least four. On either side the four
attachments are distinct, for removing a repeated endpoint would leave
a nonsingleton shore with boundary at most three. Each shore is
connected. A bridge in it would require at least two ports on either
side of the bridge, hence exactly two each. Their distinct ends would
give a proper three-edge cut. Thus both shores are bridgeless.

Cap either shore by two adjacent vertices, assigning two ports to
each in any order. The resulting smaller cubic graph is
$3$-edge-connected. A cut separating the two cap vertices and splitting
the retained shore uses their link and at least two internal edges of
the shore. If it separates only the cap vertices it costs three.
A cut keeping them together lifts to $H$.

\smallskip
\noindent\emph{The four ports.}
On the four labels make an auxiliary graph, joining two if they are
the exact boundary trace of some edge choice having degree two
everywhere on $Y$. Given distinct $i,j$, group them on one cap vertex
of the capped $Y$. Complement a matching containing $j$. The factor
uses $i$, the cap link and one of the other two ports. Thus $i$ has
a partner different from any specified $j$, and the missing pairs
form a matching. The available pairs therefore contain a square.
If $H[Y]$ itself is a square, use its cyclic order. Deleting the edge
between two consecutive ports leaves a spanning path with precisely
those ends.

Cap $X$ with opposite labels of the auxiliary square together. Apply
induction to this graph, still omitting $e^*$, which survives since
$v\in X$. The factor meets the cut of the cap pair. If the link is
used, exactly two labels are active, one from each opposite pair, so
they form an available pair. If the link is unused, all four labels
are active. This trace is realizable on $Y$ by complementing a perfect
matching containing the link of its cap. Glue the chosen traces,
keeping the internal edges of $X$ unchanged.

When $H[Y]$ is a square, use the spanning path above for two active
labels. For four, the exterior paths pair the four active ends.
Take a perfect matching of the square different from that pairing.
Two distinct pairings on four points give a single circuit on joining.
Thus in either case all of $Y$ belongs to one factor circuit.

\smallskip
\noindent\emph{Checking every cut.}
A cut with $Y$ on one side descends to the capped exterior with its
labels unchanged. A shore of a large four-edge cut strictly inside $Y$ violates
minimality. It remains to consider a large four-edge cut crossing
$Y$. The four nonempty corners have boundary at least three, and the
boundaries of either pair of opposite corners sum to at most eight,
by submodularity applied also after complementing one shore. A corner
of boundary three is a singleton. Its two adjacent corners then have
odd order at least three, since the original shores have even order
at least four. Both would have boundary at least five, violating their
opposite-pair inequality. This also rules out any boundary above four,
as its opposite would have boundary at most three.

Thus every corner has boundary four. The two corners inside $Y$ are
pairs by minimality, each inducing an edge. Now $|Y|=4$ and each
vertex has one port, so $H[Y]$ is a square. The choice just made puts
its four vertices on a single circuit and meets every cut splitting
them simultaneously. This completes the induction.
\end{proof}

\begin{lemma}[Square merges]\label{lem:squares}
In a block with designated vertex $o$, one can arrange that no square
avoiding $o$ alternates between edges on two distinct factor circuits
and two edges outside the factor. The procedure preserves all required
cut intersections and the prescribed omission at $o$, and takes
$O(n^3)$ time on $n$ vertices.
\end{lemma}

\begin{proof}
Whenever such a square occurs, remove its two factor edges and add
the other two. This joins two disjoint paths into one circuit and
coarsens the circuit partition. Every cut missed afterwards was missed
beforehand, and the incidences at $o$ are unchanged. The circuit count
decreases by one. Relabel the circuits after each merge and scan pairs
of factor edges, testing the two possible cross connections in constant
time using the cubic adjacency lists. Each scan costs $O(n^2)$ and
there are at most $n$ scans including the last one.
\end{proof}

In particular, in a partition of a block into at least three parts, a
square on degree-three parts avoiding the part of $o$ cannot alternate
between two distinct projected factor components and two nonfactor
edges. Each such part is a singleton, since a larger one would exhibit
a proper three-edge cut. Edges in different projected components must
belong to different original circuits, so the square would survive
as a forbidden merge in the block.

The same conclusion holds before splitting into blocks. We record the
argument to clarify how the prescription interacts with shared labels.

\begin{corollary}\label{cor:global-squares}
The spliced factor $F$ meets every three-edge and four-edge cut of $G$.
For any connected partition of $G$, no square on degree-three parts
avoiding the part of $\rho$ alternates between two edges in distinct
projected factor components and two edges outside $F$.
\end{corollary}

\begin{proof}
Apply the circuit contraction argument in the three-edge step of
Lemma~\ref{lem:prescribed} at each splice. In particular each three-edge
cut has exactly two factor labels and these lie on the same circuit.

Suppose there is such a square, on four parts $A_1,\ldots,A_4$ in
cyclic order. Each part is a singleton or a descendant shore in the
tree rooted at $\rho$. Let $S$ be the smallest node containing all
four. Its children meeting the four parts are either contained in one
of them or contain whole parts, by laminarity. No child can contain
just two parts. Opposite parts require four crossing edges. For
consecutive parts the two square edges leaving the pair are either
both nonfactor edges or factor edges of different circuits. Neither
is possible at a three-edge cut.

Distinct nested three-edge shores $A\subsetneq B$ share at most one
boundary label, since
$d(B\setminus A)=6-2|\delta(A)\cap\delta(B)|\ge3$.
A child containing just one part strictly would share the two square
labels at that part with its cut. A child containing three parts would
give the same contradiction for its complement and the remaining part,
since the complement also contains $\rho$. Thus the four parts appear
as four separate vertices of the block of $S$, all avoiding its
designated vertex. The two factor edges are on distinct local circuits
because splicing never splits a circuit. This contradicts
Lemma~\ref{lem:squares}.
\end{proof}

\section{Simultaneous deletions and switch estimates}\label{sec:deletions}

\subsection{The projected factor}

Fix a block $B$ and a partition $P$ into $p\ge2$ connected parts. Let
$J$ be the quotient, with $m$ edges. It is $3$-edge-connected by cut
lifting. A \emph{group} is a component of the projection of $F_B$,
isolated vertices included. Write $q$ for the number of groups and $Q$
for the graph obtained by contracting them in $J$. Every union of groups
lifts to a union of whole factor circuits, including circuits hidden
within parts. Hence if $q\ge2$, every nonempty proper set in $Q$ has
at least five exits.

At a vertex of $J$ let $d$ be its degree, $f$ its projected factor degree,
and $r=d-f$. Call the vertex \emph{light} if $d=3$ and \emph{heavy}
otherwise. A light vertex has $f=2$, since the factor meets the cut and
$f$ is even. For $p\ge3$ all light vertices are singleton parts.
Let $h$ count the vertices with $f=0$. A group consisting only of light
vertices is \emph{pure}. When $p\ge3$ it is a whole original factor
circuit.

\subsection{The groups to be reduced}

For $q\ge2$ call a group with exactly one heavy vertex $X$, with $d=f=4$,
and $z\in\{5,6\}$ light vertices a \emph{petal group}. The projected
factor consists there of two returns from $X$ to $X$ along disjoint
runs of light vertices. Indeed the lights have factor degree two and
a separate circuit would be another group. No return has length one
since loops were discarded. A return through a single light vertex
$v$ would give
\[
 d(X\cup\{v\})=4+3-4=3
\]
in the block, identifying parts with their vertex sets. The complement
contains another group with at least five exits, so the cut would be
proper. The same argument rules out a one-light return through any
degree-four part when $q\ge2$. The two run sizes in a petal group are
therefore
\[
 (t_1,t_2)=(2,3),\ (2,4),\ \text{or }(3,3).
\]
An internal nonfactor edge would consume two of the $z$ remaining
incidences and leave at most four exits. Thus there is one exit at
each light vertex. The same count shows that a pure pentagon or
hexagon is chordless.

When $q\ge2$, mark every pure pentagon, pure hexagon and petal group
except the group containing the part of $o$. This permits one mark
when $q=2$. For $q=1$ mark nothing. Let $n_5,n_6,n_P$ count the three
kinds of marks, respectively. Recall that $C(J)$ counts in expectation
only the components containing an edge of a uniform even set.

\begin{lemma}[Simultaneous reductions]\label{lem:simultaneous}
With this marking, for $p\ge2$,
\begin{equation}\label{eq:deletion-count}
 C(J)\le \frac34+\frac{2m-2p+2h-2}{16}
              -\frac{n_5}{16}-\frac{n_6}{32}-\frac{n_P}{16}.
\end{equation}
\end{lemma}

\begin{proof}
We first expand $J$ to a cubic graph $B^*$ without changing the edges
between groups. We then delete one edge in each marked group, suppress
its ends, and bound the loss in the expected component count.

\medskip
\noindent\emph{Cubic expansion.}
A port is a labeled incidence at the vertex being expanded. Replace a
vertex of factor degree zero by a $d$-circuit, one port at each vertex.
If deletion of the old vertex leaves several components, list one port
towards each around the circuit, then a second port towards each in the
same order, then the rest. Each component supplies at least three ports.
A cut of size at most two splitting the circuit would have exactly two
circuit crossings and no others. A proper interval of ports would then
be a union of whole exterior components. This is impossible for connected
exterior, and otherwise the two chosen pairs of ports for any two components
interlace. Cuts keeping the circuit intact lift.

At a vertex of positive factor degree and degree $d\ge4$, distinguish
two ports joined outside the vertex within the group. Use two edges of
a simple circuit in the projected even factor, allowing a circuit of
length two. Such a return lifts through any previously expanded
vertices. Split off the first distinguished port and one partner other
than the second distinguished port onto a new cubic vertex joined by a
link to the remainder. At least two partners are available.

If the exterior is disconnected, take the partner towards a different
component from the distinguished ports. Both these components then have
ports on both copies, since each supplied at least three. Separating
the copies costs the link and at least one further crossing in or to
each of those components. If the exterior is connected, a cut of size
at most two separating the copies must split the exterior. Otherwise
at least two ports cross in addition to the link. The split would use
one exterior bridge separating precisely the two chosen ports from all
others. At most one partner can cause this failure. Indeed two different
choices give crossing bipartitions of the ports, with a port outside
the three involved since $d\ge4$. Two bridge bipartitions in a connected
graph cannot cross, as either bridge lies entirely on one side of the
other. Cuts keeping the copies together lift as before.

Continue on the remainder with the new link as first distinguished port.
Its degree has decreased by one, and the exterior return extends through
the new vertex. The result is a tree on $d-2$ vertices with every link
on the path between the original distinguished ports. The return closes
this path. Every factor edge also remains on a circuit, by lifting
through the trees. Thus each expanded group induces a connected
bridgeless graph, since any further internal edges join vertices already
connected. The zero-factor circuits have this property as well.
Leaving light vertices alone gives a $3$-edge-connected cubic graph of
order
\begin{equation}\label{eq:expansion-size}
 N=\sum_{v\in V(J)}(d_v-2)+2h=2m-2p+2h.
\end{equation}

In a petal group distinguish the ends of one return. Either possible
partner lies on the other return. Thus the copies $x_1,x_2$ of $X$
are joined by the link $x_1x_2$ and by two paths with $t_1,t_2$ internal
light vertices; see Figure~\ref{fig:petal-suppression}. In particular the circuit consisting of the short path
and the link has length four or five.

\begin{figure}[tbp]
\centering
\begin{tikzpicture}[
 x=.079\linewidth,y=.94cm,line cap=round,line join=round,font=\small,
 edge/.style={draw=black!85,line width=.75pt},
 port/.style={draw=black!62,dash pattern=on 2pt off 1.6pt,line width=.7pt},
 choice/.style={draw=teal!68!black,line width=1.55pt},
 heavy/.style={draw=black,fill=white,circle,inner sep=0pt,minimum size=5.6pt,line width=.8pt}]
 \foreach \off/\shortn/\longn in {-4/2/3,0/2/4,4/3/3}{
   \begin{scope}[shift={(\off,0)}]
     \node at (0,2.17) {$(\shortn,\longn)$};
     \coordinate (L) at (-1.46,0);
     \coordinate (R) at (1.46,0);
     \draw[edge] (L)--(R);
     \foreach \sign/\num/\name in {1/\shortn/h,-1/\longn/g}{
       \coordinate (\name0) at (L);
       \foreach \j [evaluate=\j as \prev using int(\j-1)] in {1,...,\num}{
         \pgfmathsetmacro{\ang}{180-180*\j/(\num+1)}
         \coordinate (\name\j) at ({1.46*cos(\ang)},{\sign*1.27*sin(\ang)});
         \draw[edge] (\name\prev)--(\name\j);
         \draw[port] (\name\j)--({1.87*cos(\ang)},{\sign*1.72*sin(\ang)});
       }
       \draw[edge] (\name\num)--(R);
     }
     \ifnum\shortn=2
       \draw[choice] (L)--(h1)--(h2);
     \else
       \draw[choice] (h1)--(h2)--(h3);
     \fi
     \foreach \j in {1,...,\shortn} \fill (h\j) circle (2pt);
     \foreach \j in {1,...,\longn} \fill (g\j) circle (2pt);
     \node[heavy] at (L) {};
     \node[heavy] at (R) {};
     \node at (-.84,-.29) {$x_1$};
     \node at (.84,-.29) {$x_2$};
   \end{scope}
 }
 \draw[black!25] (-5.64,-2.05)--(5.64,-2.05);
 \node at (0,-2.55) {Suppression at a shared exit};
 \begin{scope}[shift={(-3.11,-3.75)}]
   \foreach \sg in {-1,1}{
     \coordinate (a\sg) at (.58*\sg,0);
     \coordinate (b\sg) at (1.62*\sg,0);
     \coordinate (x\sg) at (.58*\sg,-1.04);
     \coordinate (y\sg) at (1.62*\sg,-1.04);
     \draw[edge] (a\sg)--(x\sg)--(y\sg)--(b\sg);
     \draw[port] (b\sg)--(2.16*\sg,.38);
     \draw[edge] (x\sg)--(.77*\sg,-1.49) (y\sg)--(1.43*\sg,-1.49);
     \draw[choice] (a\sg)--(b\sg);
     \draw[line width=.9pt] (1.1*\sg-.10,-.15)--(1.1*\sg+.10,.15);
     \node[heavy] at (x\sg) {};
     \node[heavy] at (y\sg) {};
   }
   \draw[port] (a-1)--(a1);
   \node[above] at (0,0) {$e$};
   \foreach \v/\lab in {a-1/a,b-1/b,a1/{a'},b1/{b'}}{
     \fill (\v) circle (2pt);
     \node[above=2pt] at (\v) {$\lab$};
   }
 \end{scope}
 \draw[->,line width=.75pt] (-.61,-4.3)--(.61,-4.3);
 \begin{scope}[shift={(3.11,-4.79)}]
   \draw[port] (-.58,0)--(.58,0) node[midway,above] {$e$};
   \foreach \sg in {-1,1}{
     \draw[edge] (.58*\sg,0)--(1.62*\sg,0);
     \draw[edge] (.58*\sg,0)--(.77*\sg,-.45) (1.62*\sg,0)--(1.43*\sg,-.45);
     \draw[port] (1.62*\sg,0)--(2.16*\sg,1.42);
     \node[heavy] at (.58*\sg,0) {};
     \node[heavy] at (1.62*\sg,0) {};
   }
 \end{scope}
\end{tikzpicture}
\caption{The three petal shapes after splitting the heavy vertex into
$x_1,x_2$. Filled vertices are light. Dashed edges are exits.
In each marked petal group delete one of the two bold edges, each
with probability $1/2$. Below, deleting $ab$ and $a'b'$ and suppressing their four ends
shortens the path through $e$ to one edge. The two long paths continue
below the drawing.}
\label{fig:petal-suppression}
\end{figure}

\medskip
\noindent\emph{Choosing the deletions.}
For a marked group $x$, $Q-x$ is connected, since two components would
require ten exits at $x$ and $d_Q(x)\le6$. On a pentagon choose an edge
uniformly. For a hexagon we first restrict the choice to prevent a
two-edge cut after another group is treated.

Consider a vertex $y$ with at most one edge to $x$ for which
$Q-\{x,y\}$ has two components. If a component receives exactly three
of the six labels from $x$, take that triple. Record those three labels
against their complement, including any label to $y$ in the complement.
All such records give the same unordered split. To see this, compare
components obtained by deleting two different separators in the
connected graph $Q-x$. If neither component contains the other separator
they are disjoint, since each has a path to its own separator avoiding
the other. If just one contains the other separator, the component
avoiding the first is contained in the other component. If both contain
the opposite separator, their union covers $Q-x$, since every component
away from one separator connects to it. Hence the two sets of incidences
are disjoint, nested or cover all six, and two triples must agree or
be complementary. For a fixed separator distinct components are disjoint.
If the two recorded triples are consecutive around the hexagon, forbid
the two opposite edges between them. Otherwise forbid nothing. Choose
uniformly among the remaining edges.

In a petal group use the two equiprobable choices shown below. The
assignments specify how a cut of the suppressed graph is lifted to the
graph after deletion but before suppression.
\[
\begin{array}{c|c|l}
 \text{short path}&\text{deleted edge}&\text{assignments}\\ \hline
 x_1abx_2&ab&a\mapsto x_1,\ b\mapsto x_2\\
         &x_1a&a\mapsto b,\ x_1\mapsto x_2\\ \hline
 x_1a_1a_2a_3x_2&a_1a_2&a_1\mapsto x_1,\ a_2\mapsto a_3\\
                 &a_2a_3&a_2\mapsto a_1,\ a_3\mapsto x_2
\end{array}
\]
On an opened pure circuit assign each end to its internal path neighbor.
Use independent draws for the deletions in different groups, independent
also of the even sets.

\medskip
\noindent\emph{Connectivity after suppression.}
The argument works for any subset of the planned deletions. Call groups
already treated by deletion and suppression \emph{treated}. Each retains
a connected interior. An opened pure circuit is a path.
Each surviving end carries its own exit and that of its suppressed
neighbor. In the first petal row the
long path and link form a circuit with one exit per vertex. In each
other row a circuit remains with one pendant vertex carrying two exits.
In the second row $x_1$ has disappeared and the long circuit has shortened
by one. The pendant carries the consecutive labels of $a,b$, of $a_2,a_3$,
or of $a_1,a_2$, respectively. Its attachment vertex is the only survivor
without an exit and has three internal incidences. The unique internal
bridge separates $2$ exits from $z-2$.

In a treated group all surviving edges between distinct groups still
have their original labels. The assignments lift a cut with no increase
in size. Even if two
suppressed ends in different groups shared an exit, the intervening
chain follows its two surviving ends and crosses exactly when the
replacement edge crosses.

Suppose there is a cut of size at most two. If no treated group splits,
restoring the missing edges gives such a cut in $B^*$, a contradiction.
Each split untreated group costs at least two internal edges by
bridgelessness, and each split treated group at least one. Only the
following cases remain.

\smallskip
\noindent\emph{One split group $x$.}
The split group must be treated by the preceding paragraph.
If intact groups occurred on both sides, the sum of the boundaries of
their two unions in $Q$ would be at least ten, yet at most
$d_Q(x)+2\le8$, as at most one edge can cross between the unions.
Thus a portion of $x$ lies alone and pays for every one of its exits.
At internal cost one it has at least two exits, by the end assignments
on a path or the pendant split just described. At internal cost two it
would need no exit. Only a single petal attachment vertex could qualify,
and that costs three. This already settles $q=2$, since at most one
group was treated there.

\smallskip
\noindent\emph{Two split groups $x,y$.}
Both are treated, each costs one internal crossing, and there are no
other crossings. In particular $q\ge3$ because the group of $o$ was
protected. Write $b$ for the number of $xy$ edges in $Q$.

If one side contains no intact group, its two portions match their exits
to one another. Since
$2b=d_Q(x)+d_Q(y)-d_Q(\{x,y\})\le12-5$, each has two or three exits.
Their original light labels are consecutive along factor paths. For
a pure circuit they are an end segment, and for a petal they are the
pendant pair or, when $z=5$, the three lights of the long path. The
other complement at $z=6$ has four exits. For two labels the two factor
adjacencies and the matching give an alternating square. For three,
transport the two path adjacencies on either side to the same three
labels. Two sets of two among the three possible adjacencies intersect.
Again there is an alternating square. Its four vertices are original
singletons avoiding $o$, and its two factor edges lie in distinct groups.
This contradicts Lemma~\ref{lem:squares}.

Suppose instead that the intact groups have nonempty unions $S,T$ on
the two sides. There are no $ST$ edges. Each component of $Q-\{x,y\}$
needs five exits and at most twelve are available, so $S,T$ are exactly
its components. Put $d_x=d_Q(x)$ and $d_y=d_Q(y)$. Then
$d_Q(S)+d_Q(T)=d_x+d_y-2b\ge10$, whence $b\le1$.
If $S$ sends $i,i'$ edges to $x,y$, respectively, the cuts of
$S\cup\{x\}$ and $S\cup\{y\}$ give
\[
 i-i'\le d_x-5,\qquad i'-i\le d_y-5.
\]
The same inequalities hold for $T$. Each row sum of the two allocations
is at least five and the column sums are $d_x-b,d_y-b$. Up to
interchanging sides and equal-degree columns this gives
\[
\begin{array}{cc|cc}
 (d_x,d_y)&b&S&T\\ \hline
 (5,5)&0&\multicolumn{2}{c}{\text{equal entries cannot sum to five}}\\
 (5,6)&0&(2,3)&(3,3)\\
 (6,6)&0&(2,3)&(4,3)\\
 (6,6)&0&(3,3)&(3,3)\\
 (6,6)&1&(2,3)&(3,2)
\end{array}
\]
Thus one degree-six group divides its exits three and three. In the
last row the link $xy$ lies wholly on one side, raising a two there
to three. For the column increased from two to three, the recorded triple
comes from the component on the side opposite the surviving $xy$ edge.
In every earlier feasible row a component supplies the triple directly.
A six-exit petal can split only two against four at cost one. Thus the
group is a hexagon. Its portions are end segments of the opened path,
so the deleted edge lay between the two consecutive triples, contrary
to its exclusion.

This proves $3$-edge-connectivity at every stage. Each group retains
a vertex. The graphs have order at least two and a loop at a cubic
vertex would leave only one exit. They are therefore loopless.

\medskip
\noindent\emph{Loss of nonempty components.}
Perform the deletions successively. The circuit about to be treated is
chordless with connected exterior. Indeed the other groups are connected
and joined according to $Q-x$. For a petal the internal vertices of
the longer path also remain outside the short circuit, forming a path
with an exit at every vertex. Suppression elsewhere retains each exit
and creates no chord on the current circuit.

On a circuit of length $k$ the active exits are consequently uniform
over the $2^{k-1}$ even subsets, by parity completion on both shores.
Given all off-circuit bits, the two complementary completions are equally
likely. For a fixed edge, forcing its absence preserves the exterior
law, since this event has conditional probability $1/2$. Suppression
then gives the uniform law on the reduced graph by the degree-two
bijection, preserving the number of nonempty components. Thus a random
deletion amounts to choosing the completion avoiding the deleted edge.

With no active exit the conditional mean loss is $1/2$. With two it
is zero. With four the exterior pairs the ends, so one or two circuits
use them. If the deletion rule selects one completion with probability
$\pi$, the loss is at most $|\pi-1/2|$. We now sum these bounds.

\begin{itemize}
\item On a pentagon the five four-exit choices have completion sizes
two and three. Each costs at most $1/10$. The mean loss is at most
$(1/2+5/10)/16=1/16$.
\item On a hexagon nine four-exit choices have a completion of two
nonadjacent edges. With all edges eligible their deviations sum to
$9/6=3/2$. With an opposite pair excluded, one such completion contains
both excluded edges, four contain one, and four contain neither.
The sum is $1/2+4\cdot0+4/4=3/2$. The other six four-exit patterns
give complementary triples. Each triple contains one opposite pair,
since three consecutive edges give two exits and alternating edges
give six. Thus each pattern keeps two of the three opposite pairs
together. By rotation exactly four patterns keep the excluded pair
together, at cost $1/4$ each. Without exclusions these patterns cost
zero. Six active exits give alternating completions with equally many
eligible edges. The mean loss is at most $(1/2+3/2+1)/32=3/32$.
\item For a four-edge petal circuit the zero pattern costs $(1/2)/8$.
With four active exits the choices $ab,x_1a$ meet at the active vertex
$a$ and force opposite completions equally often. For a five-edge
petal circuit the zero pattern costs $(1/2)/16$. With four active
exits the choices force opposite completions unless $a_2$ is the unique
inactive vertex. This one pattern costs at most $(1/2)/16$. Either
petal rule thus loses at most $1/16$ in expectation.
\end{itemize}

Apply Lemma~\ref{lem:circuit-count}, namely
$C(H)\le3/4+(|V(H)|-2)/16$, to the final graph. Each operation saves two vertices, worth $1/8$ in this
bound. Averaging conditionally on earlier choices and telescoping
subtracts net amounts $1/16,1/32,1/16$, respectively, from the bound
at order \eqref{eq:expansion-size}. Finally the expansion contracts
onto $J$ through connected sets, giving its uniform law. Distinct
nonempty components downstairs require distinct nonempty components
upstairs, so $C(J)\le C(B^*)$. This proves \eqref{eq:deletion-count}.
\end{proof}

\subsection{What a switch saves}\label{subsec:switch-gains}

A local factor circuit projects, after omitting internal steps, to a
closed trail. A projection of length zero changes nothing. For positive
length $\ell$ count visits with multiplicity, one between successive
edges. A light vertex on the trail is visited just once, since it has
only two factor incidences.

\begin{lemma}[Gain on a trail]\label{lem:trail}
Suppose $i$ of the $\ell>0$ edges of the trail are present before a
toggle. Let $Z$ count the once-visited light vertices on it that are
isolated before the toggle. The decrease in the partition cost is at least
\begin{equation}\label{eq:trail}
 2Z-\ell+2\one_{\{i>0\}}-2\one_{\{Z=\ell\}}.
\end{equation}
These bounds may be added over all toggled circuits, with $i,Z$
evaluated in the original projection.
\end{lemma}

\begin{proof}
Removing $i>0$ edges increases the component count by at most $i-1$,
since the first removed edge belongs to a circuit in the even set.
At each counted isolate both trail edges are inserted. If some visit
is uncounted, join each run of counted vertices to its preceding
uncounted visit, in order. This decreases the component count by one
for each counted vertex. If all visits are counted, the decrease is
$\ell-1$. The edge count decreases by $2i-\ell$, giving
\eqref{eq:trail}. Different trails have disjoint edges, and both factor
edges at a light vertex belong to the same trail. Its third bit never
changes. Thus earlier toggles affect neither $i$ nor $Z$ for the next
trail. The changes telescope in any order.
\end{proof}

Call a switch \emph{local} if the block being studied is its top.
All estimates through the end of this section concern local switches.
For a pure group with $p\ge3$ and $q\ge2$ the whole circuit is visible
and the top factor is non-Hamiltonian if the circuit is local. For the
empty, singleton and consecutive-pair triggers the pairs $(Z,i)$ are
$(k,0),(k-2,1),(k-3,2)$, respectively. Indeed two absent factor bits
force the third bit to vanish. Thus the gains are at least $k-2,k-2$
and $k-4$.

Now take a trail with $t$ light visits and $s>0$ heavy visits, so that
$\ell=t+s$. Let $j'$ be the number of its light vertices touched by
the selected pattern on the original $k$-circuit. Its gain is at least
\begin{equation}\label{eq:touched}
 t-s-2j'+2\one_{\{i>0\}},
\end{equation}
since $Z=t-j'$ and $Z<\ell$. In particular an empty pattern or a hidden
singleton gains at least $t-s$. A visible singleton gains at least
$t-s-2$, and a consecutive pair at least $t-s-4$, including when one
or both edges are hidden. A hidden edge cannot touch a light visit,
as the two factor incidences there are already visible.

\begin{lemma}[Loss per heavy visit]\label{lem:local-loss}
The expected gain from a local decision on such a trail, counting zero
when no toggle occurs, is at least $-\lambda s$, where
$\lambda=41/1000$.
\end{lemma}

\begin{proof}
For a singleton uniform over all $k$ positions,
$\E j'=2t/k$ and $\Pr(i>0)=(t+s)/k$ conditional on this trigger.
Hence the singleton and empty contributions together are at least
\begin{equation}\label{eq:uniform-gain}
 [P_1(1-2/k)+P_0](t-s).
\end{equation}
For $\Delta$ restricted positions use $\E j'\le2t/\Delta$
and drop the last term in \eqref{eq:touched}. This gives
\[
 [P_1(1-4/\Delta)+P_0]t-(P_1+P_0)s.
\]
The first coefficient is nonnegative for $\Delta\ge4$, and also in
the chorded seven since $1/64-1/120>0$. For smaller position sets,
a singleton gains at least $\max(-t,t-4)-s\ge-3s$ and a pair at least
$\max(-t,t-6)-s\ge-4s$, using $s\ge1$. Here are the resulting upper
bounds on expected loss divided by $s$.
\[
\begin{array}{lc|l}
 k & j &\text{bound}\\ \hline
 5&0&(3/50)(3/5)\\
 6&0&(47/1000)(4/6)\\
 7&0&(1/25)(5/7)\\
 7&1&1/40+1/64\\
 8&0,1&1/40\\
 9&0,1&7/500\\
 9&2&3(7/1000)+7/1000\\
 10\ \text{(connected)}&0,1&3/500\\
 10\ \text{(connected)}&2&9/500\\
 10\ \text{(equal neighbors)}&0&(2\cdot3+1)/512\\
 10\ \text{(alternating)}&0&16/512\\
 k\ge11&&0
\end{array}
\]
Each entry is at most $41/1000$. In particular, at a vertex of factor
degree $f$ the total charge for local decisions is at most $\lambda f/2$.
\end{proof}

\begin{lemma}[Returns through degree four]\label{lem:returns}
Suppose $p\ge3$ and $q\ge2$.
\begin{enumerate}
\item A local trail making just one heavy visit, at a vertex of degree
four, has nonnegative expected gain.
\item In a group whose only heavy vertex has $d=f=4$, the total expected
gain of local switches is nonnegative.
\end{enumerate}
\end{lemma}

\begin{proof}
For the first assertion the lights occur consecutively in one run.
A loop would be discarded and a one-light return was ruled out above,
so $t\ge2$. The empty gain is at least $t-1$. A singleton gains at
least $t-3$ if it joins two lights, and at least $t-1$ otherwise.
For $t=2$ just one position can give $-1$, and any other position gives
at least one. The only singleton row with one position, $(k,j)=(9,2)$,
has an equally probable empty trigger.

For the pair rule the selected window comprises three successive
vertices of a ten-circuit. Touching three, two or at most one light
gives at least $t-5,t-3,t-1$, respectively. For $t=2$ at most two
windows contain both lights, since they must use the edge joining
them. The other two choices each gain at least one. For $t=3$ only
one window contains three lights and just its two neighbors contain
exactly two. The four worst gains sum to at least $-2+0+0+2=0$.
For $t=4$ only two windows contain three lights, giving a sum at least
$-1-1+1+1=0$. For $t\ge5$ each bound is nonnegative.

For the second assertion there are two heavy visits. If on distinct
trails, apply the first assertion to each local one. Otherwise the
one trail takes all $z$ lights, as any light-only trail forms its own
group. If local, it has $z\ge5$ by the exits. The empty, singleton
and pair gains are at least $z-2,z-4,z-6$. Only a pair at $z=5$ needs
attention. The two runs then have sizes two and three. Just one window
can touch three lights, giving at worst $-1$, and the other three give
at least one apiece. This proves both assertions.
\end{proof}

\section{The partition inequalities}\label{sec:budget}

For a block partition as in Section~\ref{sec:deletions}, multiply the
desired slack by $1+a$ and write
\begin{equation}\label{eq:sigma}
 \Sigma=(1+a)\bigl(wm-L_{A_B}(P)\bigr)
       =(1+a)wm-L_{U'_B}(P)-a\ell_P(F_B).
\end{equation}
The coefficient $a=7/25$ charges $2a=14/25$ per factor group, with
one group free. In a child we shall use this freedom for the entire
group containing the cap.

\subsection{The terms of the inequality}

Let $I$ be the expected number of isolated vertices of the projected
$U_B$. For each marked pentagon, hexagon and petal group assign a
bonus $1/8,1/16,1/8$, respectively, and let $b_P$ be their sum.
By fairness, uniform projection and Lemma~\ref{lem:simultaneous},
\begin{align*}
 L_{U_B}(P)
 &=m/2+2(C(J)+I-1)\\
 &\le 3m/4-p/4+h/4-3/4+2I-b_P,\\
 \ell_P(F_B)&=\tfrac12\sum_v f_v+2(q-1).
\end{align*}
At a vertex of degree $d$ there are at most $\lfloor d/3\rfloor$
components after deleting it, since each requires at least three
incidences. Thus its isolation probability is at most
$2^{\lfloor d/3\rfloor-d}$. Put
\[
 K=(1+a)w-\tfrac34=\tfrac{349}{900},\qquad
 \beta(d,r)=K\tfrac d2+\tfrac14-2^{1+\lfloor d/3\rfloor-d}
             -\tfrac14\one_{\{f=0\}}-a\tfrac f2,\quad f=d-r.
\]
In particular
\begin{equation}\label{eq:credits}
 \gamma=\beta(3,1)=\tfrac32 K-\tfrac14-a=\tfrac{31}{600},
 \qquad \beta_4=\beta(4,0)=2K-2a=\tfrac{97}{450}.
\end{equation}
For each group $R$ let $g(R)$ be the sum of its vertex terms $\beta$,
its actual bonus, and the expected gains on its nonempty trails,
including any inherited switch. For definiteness take gains in a fixed
order of toggles. Lemma~\ref{lem:trail} gives lower bounds independent
of the order. Using $\sum_v d_v=2m$ in \eqref{eq:sigma} gives
\begin{equation}\label{eq:ledger}
 \Sigma\ge \tfrac34+2a+\sum_R\bigl(g(R)-2a\bigr).
\end{equation}

\begin{proposition}[Groups with local decisions]\label{prop:groups}
Suppose $p\ge3$ and $q\ge2$. Every group avoiding the part of $o$
satisfies $g(R)\ge 14/25$. In the root block the group containing
that part satisfies $g(R)+b\ge14/25$ for some $0\le b\le1/8$.
In a child we reserve the whole group containing the singleton cap
for the rooted estimate.
\end{proposition}

\begin{proof}
All visible decisions in the groups being estimated are local. In the
root block alone allow the unmarked group of $o$ the bonus it would
have received if marked. This fictitious bonus is at most $1/8$.

\smallskip
\noindent\emph{Pure groups.}
Let $B_k$ denote the sum of the applicable bonus and the lower bound
on expected gain. The estimates preceding Lemma~\ref{lem:local-loss}
give the following entries. For the last row use $k=11$ as a lower
bound on the number of lights.
\begin{equation}\label{eq:pure-table}
\begin{array}{l|l|c}
 \text{circuit}&B_k& k\gamma+B_k\ \text{at least}\\ \hline
 5&1/8+3(3/50)&169/300\\
 6&1/16+4(47/1000)&1121/2000\\
 7,\ j=0&5/25&337/600\\
 7,\ j=1&5(1/40+1/64)&2711/4800\\
 8&6/40&169/300\\
 9&7(7/500)&563/1000\\
 10,\ \text{connected}&8(3/500)&847/1500\\
 10,\ \text{disconnected}&8(3/512)=6(4/512)&541/960\\
 k\ge11&0&341/600
\end{array}
\end{equation}
For instance the hexagon earns $6(31/600)$ at its vertices. Its
reduction saves $1/8-3/32=1/32$ in the component bound, hence $1/16$
in \eqref{eq:ledger}. A singleton leaves four isolates and one present
edge, so \eqref{eq:trail} gives $8-6+2=4$ on a trigger of total mass
$47/1000$. The resulting excess over $14/25$ is $1/2000$.

\smallskip
\noindent\emph{Heavy vertices.}
If $f=0$ the group is a single vertex of degree at least five. It has
no visible switch and earns at least $5K/2-1/8=38/45$, since the
isolation subtraction is at most $1/8$ for $d\ge5$.
Otherwise all factor degrees in the group are positive. If it contains
$z$ lights, the number of nonfactor incidences satisfies
\[
 z+\sum_{\text{heavy }v\in R} r_v\ge5.
\]
Internal nonfactor edges only increase the left side. Reserve $\gamma$
per such incidence, leaving a requirement
$D=2a-5\gamma=181/600$. A heavy vertex retains at least
\[
 H(d,r)=\beta(d,r)-\lambda f/2-\gamma r
\]
after charging the maximum local loss. For $d\ge5$,
\begin{equation}\label{eq:large-heavy}
 H(d,r)\ge\tfrac18+(K-a-\lambda)\tfrac d2+
                       \bigl((a+\lambda)/2-\gamma\bigr)r .
\end{equation}
The coefficients of $d/2$ and $r$ are $601/9000$ and $653/6000$.
Since $f$ is even, odd $d$ requires $r\ge1$. The full residual
calculation reduces to
\begin{equation}\label{eq:residuals}
\begin{array}{ll|l|c}
 d&f&\text{expression or lower bound}&H\ \text{at least}\\ \hline
 4&4&\beta_4-2\lambda &601/4500\\
 4&2&\beta_4+a-\lambda-2\gamma &3161/9000\\
 d\ge5\ \text{odd}&f>0&1/8+(5/2)(601/9000)+653/6000&3607/9000\\
 d\ge6\ \text{even}&f>0&1/8+3(601/9000)&122/375
\end{array}
\end{equation}
Every entry is positive and all but the first exceed $D$. In applying
Lemma~\ref{lem:local-loss} here, a trail confined to lights would itself
be an entire pure group. Thus each visible trail in a heavy group has
a heavy visit.

\smallskip
\noindent\emph{Only vertices of type $d=f=4$ among the heavy vertices.}
Let their number be $\nu$. Now $z\ge5$. If $\nu\ge3$, the residual is
at least $3H(4,0)=601/1500>D$. With $\nu=2$ and $z\ge6$ the total
is at least $6\gamma+2H(4,0)=2597/4500>14/25$.

For $\nu=2,z=5$ the excess before switch losses is
\[
 5\gamma+2\beta_4-2a=\frac{1241-1008}{1800}=\frac{233}{1800}.
\]
Distribute the four heavy visits among the visible trails, including
those with no switch. Every one of the five lights lies on these trails.
A trail with one heavy visit costs nothing by Lemma~\ref{lem:returns}.
The following list exhausts the possibilities.
\begin{itemize}
\item For $4$ visits on one trail, $t=5$ and $\ell=9$.
The original circuit may be longer. If switched, $k\in\{9,10\}$.
An empty pattern gains at least one, a singleton loses at most one
and a pair at most three. The singleton masses are at most $7/500$
for nine, $3/500$ for a connected ten and $2/512$ for the disconnected
singleton rule. The alternative pair rule costs at most $12/512$,
which thus bounds the loss in every case.
\item For $3+1$ and $2+1+1$ the losses are at most $3\lambda$ and
$2\lambda$, respectively.
\item For $2+2$ one trail has $t\ge3$. On this trail uniform singleton
positions cost nothing by \eqref{eq:uniform-gain}. In the restricted
rows a singleton costs at most one and has total mass at most $1/40$.
An empty pattern gains, and the alternative pair rule costs at most
$12/512<1/40$. Both trails together cost at most
$1/40+2\lambda=107/1000$.
\item For $1+1+1+1$ the loss is zero.
\end{itemize}
The largest bound is $123/1000<233/1800$.

Finally, when $\nu=1$ Lemma~\ref{lem:returns} gives nonnegative gain.
For $z\ge7$ the credit is at least $7\gamma+\beta_4=1039/1800$.
For $z=6,5$ it is at least $z\gamma+\beta_4+1/8$, respectively
$1171/1800$ and $1078/1800$. Both exceed $1008/1800$. In the
five-light case the deficit without the petal bonus would be
$155/1800$. This completes the proof.
\end{proof}

\subsection{The root block}\label{subsec:root-block}

\begin{lemma}[Root slack]\label{lem:root-slack}
For every connected partition of the root block,
$w|\delta P|-L_{A_B}(P)\ge0$. For $p\ge3$ this slack is at least
$125/256$.
\end{lemma}

\begin{proof}
For $p\ge3,\ q\ge2$ Proposition~\ref{prop:groups} in
\eqref{eq:ledger} gives $\Sigma\ge3/4+2a-1/8>0$, after removing
the one possible fictitious bonus. For $p\ge3,\ q=1$ the sole debit
cancels $2a$. A pure group then consists of all the singleton vertices
and the factor is Hamiltonian, so it initiates no switch. In a heavy
group no vertex has factor degree zero. The positive residuals
\eqref{eq:residuals} and Lemma~\ref{lem:local-loss} suffice without
the return estimates or the five-exit condition. Thus $\Sigma\ge3/4$.
In both cases $\Sigma\ge3/4\ge5/8$, so the unscaled slack is at least
$(5/8)/(32/25)=125/256$.

For $p=2$ and $m=3$ the projection of any even set is empty or a
two-edge circuit. Both have cost $2\le3w$. For $p=2$ and $m\ge4$
both vertices are heavy. If the factor crosses, $q=1$ and the preceding
positive-degree estimate applies with no light visits. If it misses,
$m\ge5$ and both vertices have $f=0$. Each earns at least $38/45$,
and no switch is visible. For $p=1$ the cost is zero. These cases
establish the root hypothesis of Lemma~\ref{lem:gluing}.
\end{proof}

\subsection{The group containing the cap}\label{subsec:cap-group}

In a child block take $p\ge3$ with $\{u\}\in P$, and let $\Gamma$
be the group containing $u$. The other groups, if any, pay their full
debits by Proposition~\ref{prop:groups}. The term $2a$ in
\eqref{eq:ledger} cancels the debit of $\Gamma$, also when $q=1$.
Since $(1+a)(3w-2)=64/75$, the remaining requirement is just
\begin{equation}\label{eq:child-target}
 g(\Gamma)\ge \frac{64}{75}-\frac34=\frac{31}{300}=2\gamma .
\end{equation}

\smallskip
\noindent\emph{Why the group is reserved.}
Take a $K_4$ root with a square factor and a Petersen child with its
two pentagons as factor. Delete a vertex of the square and a vertex of
the outer pentagon, and match the three exposed neighbors on each side,
pairing the unused incidences; see Figure~\ref{fig:ownership-petersen}(b).
The Petersen graph consists of pentagons
on the same five indices in steps one and two, joined by corresponding
spokes. It has no triangle or square, since a square using spokes would
require an adjacent pair in both orders. A smaller shore has at most
five vertices. A forest on $v$ vertices with $b$ components has boundary
$v+2b$, and a cyclic smaller shore is a chordless pentagon with five
exits. Thus the Petersen graph is $3$-edge-connected, every three-edge
cut isolates a vertex and every four-edge cut has a two-vertex shore. Both factors meet the required cuts and
admit no square merge. The joined graph is simple and cubic. Each
punctured block is bridgeless, since a bridge would need at least two
of the three attachments on each side. A cut splitting both interiors
therefore costs at least four, and any other cut lifts to a block or is
the join itself.

At the child's singleton partition we have $q=2$ and $\Gamma$ is the
outer pentagon. The top of its global circuit is Hamiltonian, so it
never switches. Even granting the largest fictitious bonus would give
only
\[
 5\gamma+1/8=23/60<14/25.
\]
Its actual vertex credit alone suffices for \eqref{eq:child-target}.

\begin{lemma}[Inherited switch]\label{lem:inherited}
Suppose the projection of $D_u$ has $t$ light visits including $u$
and $s$ heavy visits. Conditional on its trigger above the block and
on any original trace at $u$ of positive conditional probability, the
expected increase of $\ell_P$ from this toggle is at most
$t/2+s-1/2$.
\end{lemma}

\begin{proof}
Both factor edges at $u$ survive, so $t\ge1$ and $\ell=t+s\ge2$.
Use Lemma~\ref{lem:trace}. For a light vertex $v\ne u$ of this trail,
$B-\{u,v\}$ is connected. Every parity-compatible choice at $v$ with
the given trace has equally many completions there. Indeed the sum of
the remaining parity demands is even, and tree routing suffices. If
$uv$ is absent from the graph there are four choices, one isolating
$v$. If $uv$ exists and has bit zero there are two choices, one
isolating $v$. If its bit is one, isolation is impossible. All these
statements concern the original bits, as allowed by Lemma~\ref{lem:trail}.

For nonzero trace, two edges are present at $u$, at least one of them
on $D_u$. Thus $i>0$ and $Z<\ell$. At most two other lights have a
selected edge to $u$, so $\E Z\ge\max(0,t-3)/4$. The expected
increase is at most
\[
 t+s-2-\tfrac12\max(0,t-3)\le t/2+s-1/2.
\]

For zero trace and $s>0$, $u$ is isolated and
$\E Z\ge1+(t-1)/4$. The all-isolated penalty is absent. Dropping
the favorable term for $i>0$ bounds the increase by $t/2+s-3/2$.

For zero trace and $s=0$ the trail is a whole circuit. Its length
$t$ is at least five if $q\ge2$, and at least four if $q=1$ since
then the circuit spans the block. Its two distinct neighbors of $u$
each have isolation probability $1/2$. Hence
$\E Z\ge2+(t-3)/4$. Here $Z=\ell$ exactly when $i=0$ by parity,
and this event implies isolation of one specified neighbor. Its
probability is at most $1/2$. The two indicator terms in the increase
therefore contribute $4\Pr(i=0)-2\le0$ in expectation. The increase
is at most $t-4-(t-3)/2=t/2-5/2$ in expectation.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
The bound $t/2+s-1/2$ of Lemma~\ref{lem:inherited} is nonnegative. Averaging over the incoming
trace and using the trigger probability at most $3/50$ gives a charge
of at most
\begin{equation}\label{eq:cap-charge}
 (3/100)t+(3/50)s-3/100.
\end{equation}
This also bounds the charge if the trigger is impossible.

If $\Gamma$ is pure, it is one circuit of length $k\ge4$.
Its credit is at least
\[
 k(\gamma-3/100)+3/100=k(13/600)+3/100
 \ge7/60>31/300.
\]
In particular the possible Hamiltonian $K_4$ child is included. As a
direct check at its singleton partition, $C(K_4)=7/8$ and the expected
number of isolates is one. Thus $L_{U_B}=19/4$ and $\ell_P(F_B)=4$.
Before the inherited toggle the scaled slack is
$512/75-19/4-28/25=287/300$. The charge $9/100$ leaves
$13/15>64/75$.

If $\Gamma$ has a heavy vertex, each light retains at least $13/600$.
Every heavy vertex in it has positive factor degree. A local heavy
visit costs at most $41/1000<3/50$ and an inherited visit at most
$3/50$, so the retained amount is at least $\beta(d,r)-3f/100$.
The three bounds are
\[
 \begin{array}{l|l}
 d=f=4 & \beta_4-12/100=43/450\\
 d=4,\ f=2 & \beta_4+a-6/100=98/225\\
 d\ge5 & 1/8+(K-a-3/50)(5/2)=11/45 .
 \end{array}
\]
The last uses $f\le d$ and a positive coefficient of $d$. One heavy
vertex together with the cap light $u$ and the refund in
\eqref{eq:cap-charge} already gives
$43/450+13/600+3/100=53/360>31/300$.
Thus \eqref{eq:child-target} holds for every required child partition.
A single inner part needs no estimate by Lemma~\ref{lem:cap}.

The set in \eqref{eq:mixture} is even and satisfies
\eqref{eq:base-marginal}. Lemma~\ref{lem:root-slack} and the child inequality
now give both hypotheses of Lemma~\ref{lem:gluing}. We obtain a single
law of connected spanning even multisets on $G$ with
$W_e\in\{0,1,2\}$ and $\E W_e\le8/9$ for every edge.
Appendix~\ref{app:slack} gives an explicit sampling algorithm.
\end{proof}

\section{Constructing tours}\label{sec:algorithms}

For a given nonnegative rational price vector $c$, the construction
uses the original graph and its capped blocks. No partition needs to
be guessed. All choices among equally eligible trigger positions can
be fixed by an ordering of the labels.

\medskip
\noindent\fbox{\begin{minipage}{\dimexpr\linewidth-2\fboxsep-2\fboxrule\relax}
\small
\textbf{A tour for fixed prices}
\begin{enumerate}
\setlength{\itemsep}{3pt}
\item Split along the proper three-edge cuts. Choose factors from the
root down by Lemma~\ref{lem:prescribed}, finishing the square merges
in each parent before prescribing the omitted labels in the children.
Splice the factors to form $F$.
\item With probability $7/32$ take $A=F$ and go to step 4. Otherwise
draw one uniform even set $U$ of $G$ by assigning independent fair bits
off a spanning tree and completing parity on the tree.
\item For each circuit of $F$ read its top pattern in the original $U$.
Apply Table~\ref{tab:triggers} once there, skipping Hamiltonian tops.
Toggle all triggered circuits in full to obtain $A$.
\item In the root block and in each child with its cap removed, contract
the components of the local restriction of $A$. Take a Kruskal tree
at prices $c$ in each quotient. Return $A$ with two copies of every
tree label added.
\end{enumerate}
\end{minipage}}
\medskip

For example, at an eligible pentagon each singleton pattern has mass
$1/32$. Accept it with probability $48/125$, giving total probability
$5(1/32)(48/125)=3/50$. A rational coin of probability $p/q$ can be
tossed exactly by drawing $\lceil\log_2 q\rceil$ fair bits as an integer,
retrying if it is at least $q$, and accepting below $p$. Fewer than two
trials suffice in expectation for $q>1$. With the implementation below, the
experiment including this thinning runs in expected polynomial time with fair
bits.

For a direct polynomial implementation, test sets of three or four
edges for disconnection and check the shore sizes. The matching calls
in Section~\ref{sec:prescribed} use the polynomial general matching
algorithm of Edmonds~\cite{Edmonds1965}.
Force a matching edge by removing its ends and restoring it after
matching the rest. The four-port construction needs only a constant
number of matching calls to store witnesses, followed by recursion
on the capped exterior alone. For a three-edge split the two values
of $|V|-2$ sum to the old value. In the four-edge recursion this
positive integer strictly decreases. All proper splits have children
of order at least four, and the two-vertex base is immediate. Thus the
number of leaves and the number of one-child steps are both linear
in the original order. Lemma~\ref{lem:squares} handles the merges.
All remaining graph operations and rational price comparisons are
polynomial. The cubic expansions, group marks, random deletions and
component counts of Section~\ref{sec:deletions} enter only the proof.

Lemma~\ref{lem:gluing} gives
\[
 \E[c\cdot W]\le \tfrac89\sum_e c_e
        =\tfrac43\,c\cdot x,\qquad x=\tfrac23\one .
\]
This compares the returned tour with the specified fractional point.
If $x$ is an optimal subtour solution for metric costs, shortcutting an
Euler tour gives the corresponding bound relative to the relaxation.
For arbitrary prices $c\cdot x$ can exceed the optimum, for instance
when the edges of a Hamiltonian circuit are free and the other edges have
positive prices. Also, the choice of connecting trees depends on $c$.
Obtaining one efficiently sampled law for all coordinates requires a
further argument.

\appendix
\section{Strict slack and a simultaneous sampler}\label{app:slack}

\subsection{The same law at a smaller target}

Set
\[
 \delta=\frac1{23040},\qquad w_*=\frac89-\delta,\qquad
 \epsilon=(1+a)\delta=\frac1{18000}.
\]
Keep all choices in \eqref{eq:mixture} and Table~\ref{tab:triggers}.
In \eqref{eq:sigma} we lose exactly $\epsilon m$ and hence need only
replace each vertex term by $\beta_*(d,r)=\beta(d,r)-\epsilon d/2$.
In particular
\[
 K_*=\frac{6979}{18000},\qquad
 \gamma_*=\gamma-\frac{3\epsilon}{2}=\frac{619}{12000},\qquad
 \beta_{4*}=\beta_4-2\epsilon=\frac{1939}{9000}.
\]
We have $21/32<w_*$ and $2<3w_*$, so the edge and small-cut tests
still hold.

\smallskip
\noindent\emph{Pure groups.}
Subtract $k/12000$ in \eqref{eq:pure-table}, using $11\gamma_*$
for all lengths at least eleven. The following are the exact lower
bounds on the \emph{excess} over $14/25$.
\[
 \begin{array}{l|r@{\qquad}l|r}
 5&7/2400&6&0\\
 7,\ j=0&13/12000&7,\ j=1&101/24000\\
 8&1/375&9&9/4000\\
 10,\ \text{connected}&23/6000&10,\ \text{disconnected}&13/4800\\
 k\ge11&89/12000&&
 \end{array}
\]
In particular the hexagon uses all the available credit,
\[
 6\cdot\frac{619}{12000}+\frac1{16}
     +4\cdot\frac{47}{1000}=\frac{14}{25}.
\]

\smallskip
\noindent\emph{Heavy groups.}
For $f=0$ the bound is $5K_*/2-1/8=6079/7200>14/25$.
At positive factor degree the new residual requirement is
$D_*=2a-5\gamma_*=29/96$. The coefficients in
\eqref{eq:large-heavy} become
\[
 K_*-a-\lambda=1201/18000,\qquad
 (a+\lambda)/2-\gamma_*=1307/12000.
\]
Both are positive, so the same four cases suffice. With
$H_*=\beta_*-\lambda f/2-\gamma_*r$ the bounds are
\[
\begin{array}{l|l|c}
 (d,r)&\text{calculation}&H_*\ \text{at least}\\ \hline
 (4,0)&\beta_{4*}-2\lambda&1201/9000\\
 (4,2)&\beta_{4*}+a-\lambda-2\gamma_*&6323/18000\\
 (5,1)&1/8+(5/2)(1201/18000)+1307/12000&7213/18000\\
 (6,0)&1/8+3(1201/18000)&1951/6000
\end{array}
\]
The last two rows bound all odd and even degrees at least five,
respectively. Each of the last three rows exceeds $D_*$ and all are
positive, including for the one-group test.

When every heavy vertex has $d=f=4$, three residuals give
$1201/3000>D_*$. Two heavy vertices with six or more lights give
at least $6\gamma_*+2H_*(4,0)=83/144>14/25$. With five lights and
two heavy vertices the excess before losses is
\[
 5\gamma_*+2\beta_{4*}-2a
 =\frac{233}{1800}-\frac{23}{36000}
 =\frac{4637}{36000}>\frac{123}{1000}.
\]
For one heavy vertex the gain estimate is unchanged. The bounds for
$z\ge7$, $z=6$ and $z=5$ are, respectively,
\[
 7\gamma_*+\beta_{4*}=\frac{4151}{7200},\qquad
 6\gamma_*+\beta_{4*}+\frac18=\frac{11699}{18000},\qquad
 5\gamma_*+\beta_{4*}+\frac18=\frac{21541}{36000}.
\]
All exceed $14/25$. The root constant and the allowance for its one
unmarked group are unchanged.

\smallskip
\noindent\emph{The child.}
The required contribution from the reserved group is now
\[
 (1+a)(3w_*-2)-\tfrac34=\tfrac{31}{300}-3\epsilon=2\gamma_* .
\]
An inherited light retains $\gamma_*-3/100=259/12000$. A pure group
therefore gives at least $4(259/12000)+3/100=349/3000$.
For a heavy vertex, after charging $3f/100$, the respective bounds are
\[
\begin{array}{l|l}
 d=f=4&\beta_{4*}-12/100=859/9000\\
 d=4,\ f=2&\beta_{4*}+a-6/100=3919/9000\\
 d\ge5&1/8+(K_*-a-3/50)(5/2)=1759/7200 .
\end{array}
\]
The smallest, together with the cap and the refund, gives
$859/9000+259/12000+3/100=5293/36000$. Both child bounds exceed
$2\gamma_*$. This verifies every term affected by the change of target.

It follows from Lemma~\ref{lem:gluing} that the fixed-price experiment
has expected cost at most $w_*\sum_e c_e$, and by separation there is a
simultaneous law at $w_*$. Relative to the specified point the ratio is
\begin{equation}\label{eq:strict-ratio}
 \frac32w_*=\frac43-\frac1{15360}.
\end{equation}

\subsection{Constructing a list with certified means}\label{subsec:list}

Let $M=|E(G)|$, $w=8/9$, and set
\[
 b=w-\delta/2,\qquad \eta=\delta/8,\qquad
 T=\min\{2^j:j\in\mathbb Z_{\ge0},\ 2^j\ge4M/\eta^2\}.
\]
At any nonzero nonnegative rational price vector $r$ run independent
trials of the fixed-price experiment until
$r\cdot W\le b\sum_e r_e$. Markov's inequality gives
\[
 \Pr\{r\cdot W\le b\textstyle\sum_e r_e\}
 \ge1-\frac{w_*}{b}=\frac{\delta}{2b}.
\]
At zero prices take the first trial. Thus the expected number of
trials is bounded independently of the encoding of $r$.

Start with $r_{1,e}=1$ for every edge. In round $s=1,\ldots,T$ take
a tour $W_s$ meeting this test at $r_s$, and put
\[
 r_{s+1,e}=r_{s,e}(1+\eta W_{s,e}).
\]
The total weight increases by a factor at most $1+\eta b$ per round.
For any edge $e$, $\log(1+x)\ge x-x^2/2$ for $x\ge0$ (differentiate),
and $0\le W_{s,e}\le2$. Hence
\[
 \eta\sum_{s=1}^T W_{s,e}-2\eta^2 T
 \le\log r_{T+1,e}
 \le\log\Bigl(\sum_f r_{T+1,f}\Bigr)
 \le\log M+\eta bT .
\]
Since $\log M\le M$, every accepted list satisfies simultaneously
\begin{equation}\label{eq:empirical}
 \frac1T\sum_{s=1}^T W_{s,e}
 \le b+2\eta+\frac{\log M}{\eta T}
 \le b+2\eta+\eta/4
 =w-\frac{7\delta}{32}<\frac89 .
\end{equation}

All factors in the update have a common constant denominator. At round
$s$ one may store weights with a common denominator raised to the power
$s-1$, so each numerator and denominator has $O(s)$ bits. Sums require
only $O(\log M)$ further bits. For externally supplied prices one may
first clear denominators with their product, whose bit length is at
most the sum of their bit lengths. Thresholds, comparisons and updates are
exact. Since $T<8M/\eta^2$, the expected total bit complexity and output
length are polynomial. Each trial uses fresh randomness conditional on
the current weights. The success bound ensures almost sure termination
and the deterministic calculation \eqref{eq:empirical} certifies every
output list. One may check the certificate simply by summing its columns.
An independent uniform index into this list uses $\log_2 T$ fair bits and
samples the desired distribution. This Las Vegas construction certifies the
$8/9$ target. The smaller $w_*$ supplies slack for the acceptance test
and the weight updates. The constants in the running time are large.

\subsection{Equality on every edge}\label{subsec:list-equality}

The list can be padded so that every mean is exactly $\tfrac89$, still with all
multiplicities in $\{0,1,2\}$. As in the introduction, copies are added
only to unused edges. Repeat each tour of the list $18$ times. For an edge $e$
let $S_e=\sum_sW_{s,e}$, and let $Z_e$ be the number of indices $s\le T$ with
$W_{s,e}=0$. In the repeated list choose $8T-9S_e$ of the $18Z_e$ tours that do
not use $e$, and add two copies of $e$ to each of them. This is possible. The
number $8T-9S_e$ is not negative by \eqref{eq:empirical}. Moreover
$S_e+2Z_e\ge T$, since every $s$ contributes at least one to the left side, and
hence $18Z_e\ge9T-9S_e\ge8T-9S_e$. The new multiplicities of $e$ add up to
\[
 18S_e+2(8T-9S_e)=16T=\tfrac89\cdot18T .
\]
The choices for different edges do not interfere, and connectivity and parity
are preserved. To sample the padded list, draw an index $s\le T$ as before and
choose an independent uniform index among the $18$ copies by drawing five bits
and retrying values at least $18$. This takes $32/18$ trials in expectation.

\section*{Authorship and verification}
James Kurz, Independent Researcher (ORCID 0009-0005-1784-7675), is the sole
author and is responsible for the content. AI tools were used extensively in
this work, to develop arguments, to check cases and arithmetic, and to draft the
text. The proofs were checked during preparation. These checks largely used
similar tools and do not constitute independent peer review.
The accompanying Lean~4 library contains a complete formal proof of
Theorem~\ref{thm:main}, with every mean equal to $\frac89$ and also at the smaller
value $\frac89-\frac1{23040}$, and of the cubic and quartic baseline bounds. It does
not contain Theorem~\ref{thm:path}, Proposition~\ref{prop:reduction} as a statement
about metrics, or the running-time bounds. The computations in
Section~\ref{subsec:evidence} concern Conjecture~\ref{conj:matching} and the
prescribed unmatched vertex property of Lemma~\ref{lem:near-perfect}. No proof
relies on them. The running-time
bounds are theoretical. The sampler has not been implemented or tested.

\bibliographystyle{plain}
\bibliography{references}

\end{document}